\documentclass[10pt,reqno]{amsart}
\usepackage[a4paper,top=17mm,bottom=17mm,left=18mm,right=18mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,xcolor,indentfirst}
\usepackage{microtype}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=red,linktoc=all,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\makeatletter
\newcommand{\printcontents}{%
  \begingroup
  \small
  \renewcommand*{\contentsnamefont}{\bfseries}%
  \def\@dotsep{4.5}%
  \renewcommand*{\l@section}{\@tocline{1}{0pt}{1pc}{}{\bfseries}}%
  \renewcommand*{\l@subsection}{\@dottedtocline{2}{3em}{0pt}}%
  \tableofcontents
  \removelastskip
  \addvspace{8pt}%
  \endgroup
}
\makeatother
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{example}[thm]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\G}{\Gamma}
\newcommand{\Or}{\mathcal O}
\newcommand{\av}{\mathbb E}
\newcommand{\ol}{\overline}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\SL}{SL}
\title[Strong approximation for Markoff-type cubic surfaces]{Strong approximation for Markoff-type cubic surfaces}
\author[Z. Fang]{ZiHang Fang}
\address{School of Mathematical Sciences, University of Science and Technology of China, 96 Jinzhai Road, Baohe District, Hefei, Anhui 230026, China}
\email{\href{mailto:jiuxun@mail.ustc.edu.cn}{\textcolor{blue}{jiuxun@mail.ustc.edu.cn}}}
\author[Q. Tang]{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\textcolor{blue}{tangqy24@mails.tsinghua.edu.cn}}}
\date{December 26, 2026}
\subjclass[2020]{Primary 11D25, Secondary 11T06, 37P55, 20F36}
\keywords{Markoff surfaces, strong approximation, Vieta involutions, finite fields}
\hypersetup{pdftitle={Strong approximation for Markoff-type cubic surfaces},pdfauthor={ZiHang Fang and Qiyue Tang}}
\begin{document}
\begin{abstract}
We characterize the Markoff-type cubic surfaces over $\Q$ for which the three Vieta involutions act transitively modulo every sufficiently large prime after removal of the reductions of finite orbits. Outside the Cayley case, this holds exactly when none of the six coordinate sections at $\pm2$ on the normalized surface is a double line. For non-Cayley surfaces over sufficiently large prime fields we determine the number of large orbits, including on quadratic twists. Together these orbits miss fewer than $2^{33}$ points, uniformly in the coefficients.
\end{abstract}
\maketitle
\printcontents

\section{Introduction}\label{sec:main}

Markoff's study of indefinite binary quadratic forms \cite{Mar,MarII} led to the equation
\[
                   u^2+v^2+w^2=3uvw .
\]
For positive integral solutions the exchange of the two roots in the largest coordinate gives a descent. Indeed, for $u\le v\le w$ the polynomial $f(T)=T^2-3uvT+u^2+v^2$ satisfies
$f(0)>0$ and $f(v)=u^2-(3u-2)v^2\le0$. Except when $u=v=1$ the last inequality is strict, so the other root $3uv-w$ lies between $0$ and $v$. For $u=v=1$ the roots are $1,2$. This produces the positive triples from $(1,1,1)$ by root exchanges and permutations.

Over a prime field the order used in this descent disappears. The origin is fixed, so the classical transitivity question concerns the nonzero solutions. Baragar \cite{Bar} raised the transitivity question in 1991. Bourgain, Gamburd and Sarnak \cite{BGS,BGS2} used rotations on conic sections to obtain a giant orbit with a complement of size $O_\eps(p^\eps)$ for each $\eps>0$, and transitivity away from a sparse set of primes in the classical problem. The group in their 2016 announcement \cite{BGS} includes coordinate permutations. Chen \cite{Chen24} obtained an orbit divisibility result through nonabelian level structures, giving transitivity for all sufficiently large primes. Jabara \cite{Jab} reports connectivity for every $p\ge5$ under the three root exchanges alone, with a Wronskian estimate for large primes and a finite computation below an explicit cutoff.

Bourgain, Gamburd and Sarnak \cite[arXiv version, p.~3, following (4)]{BGS} formulated an analogue for nondegenerate cubics given by a quadratic polynomial in three variables equated to a nonzero multiple of their product. When each diagonal quadratic coefficient is nonzero, exchanging roots gives three polynomial involutions. A finite orbit in characteristic zero yields bounded orbits on reduction. The question is whether the remaining points form one orbit for every sufficiently large prime. We consider the group generated by the three involutions alone, also when the coefficients admit further symmetries. Theorem~\ref{thm:general} gives a criterion for this transitivity and Example~\ref{ex:two} exhibits the obstruction on a fixed surface over $\Q$.

\subsection{The nondegeneracy condition}

We first consider the equation
\begin{equation}\label{eq:surface}
 S=S_{A,B,C,D}:\qquad x^2+y^2+z^2+xyz=Ax+By+Cz+D .
\end{equation}
Exchanging roots in each variable gives the generators of $\G$,
\[
 R_x(x,y,z)=(A-yz-x,y,z),\quad R_y(x,y,z)=(x,B-xz-y,z),\quad
 R_z(x,y,z)=(x,y,C-xy-z).
\]
To see how a double line can arise, note that the quadratic part at $x=2s$, with $s=\pm1$, is $(y+sz)^2$.

\begin{defn}\label{def:nd}
Over a field of characteristic different from two, call the parameters \emph{nondegenerate} if none of the six sections at $x=\pm2$, $y=\pm2$, $z=\pm2$ is a double line. Equivalently, the equalities
\begin{equation}\label{eq:bad}
 B=sC,\qquad D+2sA-4+B^2/4=0
\end{equation}
cannot hold simultaneously for any $s\in\{1,-1\}$ and any ordering of the coordinates and corresponding coefficients.
\end{defn}

At $x=2s$ the polynomial is
\[
 (y+sz-B/2)^2+(sB-C)z+4-2sA-D-B^2/4 .
\]
This proves the equivalence. Replacing $(z,C)$ by $(-z,-C)$ gives the convention of \cite[Definition~1.11]{KN}. The condition allows singular surfaces, including $S_{0,0,0,0}$, whose gradient vanishes at the origin.

For a surface $V$ over $\ol\Q$ write $E(V)$ for the union of the finite $\G$-orbits in $V(\ol\Q)$. If $V$ is defined over $\Q$ and $E(V)$ is finite, choose a common reduction $\operatorname{red}_{\mathfrak p}$ of its coefficients and all these points to $\ol{\F}_p$, by evaluating their algebraic expressions at a root of a common generator's minimal polynomial as in Section~\ref{sub:reduction}. Put
\[
 E_p(V)=\operatorname{red}_{\mathfrak p}(E(V))\cap V(\F_p).
\]
In Section~\ref{sec:return} we show that $E_p(V)$ is independent of these choices for all sufficiently large $p$.

\begin{thm}\label{thm:main}
Let $A,B,C,D\in\Q$ be nondegenerate. Then $E(S)$ is finite and, for every sufficiently large prime $p$, the set
\[
 S(\F_p)\setminus E_p(S)
\]
is a single $\G$-orbit of size $p^2+O(p)$.
\end{thm}

To treat the general equation of \cite[(4)]{BGS}, we combine the mixed quadratic terms and write
\begin{equation}\label{eq:general}
 V:\quad \sum_{i=1}^3 a_i X_i^2+\sum_{\rm cyc} b_i X_j X_k+
 \sum_{i=1}^3 c_i X_i+h_0=\delta X_1X_2X_3,\qquad a_1a_2a_3\delta\ne0 .
\end{equation}
The cyclic sum ranges over the cyclic permutations $(i,j,k)$ of $(1,2,3)$. Substituting $X_i=u_i+b_i/\delta$ gives an equation of the form
$\sum_i a_i u_i^2+\sum_i l_i u_i+h=\delta u_1u_2u_3$.
The mixed terms cancel because the coefficient from the translated product at $u_j u_k$ is $b_i$. The linear and constant coefficients are
\[
 l_i=c_i+(2a_i b_i+b_jb_k)/\delta,\qquad
 h=h_0+\sum_i(a_i b_i^2/\delta^2+c_i b_i/\delta)+2b_1b_2b_3/\delta^2.
\]
Choose $r_i^2=a_i$ and put
\begin{equation}\label{eq:normalize}
 t=-\frac{\delta}{r_1r_2r_3},\qquad x_i=t\,r_i u_i,\qquad
 A_i=-\frac{t l_i}{r_i},\qquad D=-t^2h .
\end{equation}
Multiplying by $t^2$ gives \eqref{eq:surface} with $(x_1,x_2,x_3)=(x,y,z)$ and $(A_1,A_2,A_3)=(A,B,C)$. For fixed $X_j,X_k$ the two values of $X_i$ have sum $(\delta X_j X_k-b_jX_k-b_kX_j-c_i)/a_i$. The invertible affine map in $X_i$ sends those two roots to the two normalized roots, so it conjugates their exchanges. Reversing the sign of $r_i$ negates $t$, so it reverses the signs of precisely the other two coordinates and their coefficients. Hence nondegeneracy in the sense of Definition~\ref{def:nd} is independent of these choices.

\begin{thm}\label{thm:general}
Let $V$ be given by \eqref{eq:general} over $\Q$, with $\G$ generated by the three root exchanges. Suppose its normalization \eqref{eq:normalize} differs from the Cayley cubic $S_{0,0,0,4}$. Then $|E(V)|<2^{33}$. The following are equivalent.
\begin{enumerate}
\item The normalized parameters are nondegenerate.
\item For every sufficiently large prime $p$, the set $V(\F_p)\setminus E_p(V)$ is a single $\G$-orbit.
\end{enumerate}
When these conditions hold the orbit has size $p^2+O(p)$. If there is a double line, for infinitely many primes the complement of $E_p(V)$ splits into two invariant sets of size $p^2/2+O_V(p)$ each.
\end{thm}

\subsection{A uniform theorem over prime fields}

The square roots in \eqref{eq:normalize} need not lie in the prime field. To describe the rational points after this change of variables, let $p$ be odd, let $k=\ol{\F}_p$ and write
\[
 L_\xi=\{u\in k:u^p=\xi u\}\qquad(\xi=1,-1).
\]
For a triple $e=(e_x,e_y,e_z)$ of signs with $e_xe_ye_z=1$ and parameters
$(A,B,C,D)\in L_{e_x}\times L_{e_y}\times L_{e_z}\times\F_p$, put
\begin{equation}\label{eq:twist}
 S_e=S(k)\cap (L_{e_x}\times L_{e_y}\times L_{e_z}).
\end{equation}
Each $L_\xi$ is a line over $\F_p$, since $U^p-\xi U$ has $p$ distinct roots and the ratio of two nonzero roots has $p$th power equal to itself. Each involution preserves $S_e$ since $e_i=e_je_k$. Away from denominators and divisors of $2a_1a_2a_3\delta$, put $\epsilon_i=r_i^p/r_i\in\{1,-1\}$. Then
\[
 e_i=(t r_i)^p/(t r_i)=\epsilon_j\epsilon_k,\qquad
 A_i=-(t r_i)l_i/a_i,\qquad A_i^p=e_iA_i .
\]
Thus $\prod e_i=1$ and \eqref{eq:normalize} identifies $V(\F_p)$ with $S_e$.

\begin{thm}\label{thm:uniform}
For every sufficiently large prime $p$, let $e$ and the parameters be as in \eqref{eq:twist}, with $S$ different from the Cayley cubic. Define $b$ as follows. If two signs $e_i$ are negative, take $b=1$. If all signs are positive, the number of double lines among the six sections in Definition~\ref{def:nd} is $0$, $1$ or $3$, and we take $b=1$, $2$ or $4$, respectively. Then there are $b$ distinct $\G$-orbits in $S_e$, each of size $p^2/b+O(p)$, whose union misses fewer than $2^{33}$ points. The implied constant and the threshold for $p$ are absolute.
\end{thm}

\subsection{Earlier results and the two estimates}

The family \eqref{eq:surface} also describes the traces of representations of the four-punctured sphere with specified boundary traces. Cantat and Loray \cite{CL} study its dynamics and its relation with Painlev\'e VI. Lisovyy and Tykhyy \cite{LT} classify finite orbits of the extended modular action on simultaneous conjugacy classes of triples in $\SL_2(\C)$. The specialization argument in Section~\ref{sec:return} uses polynomials in one coordinate to locate all small orbits simultaneously.

For $A=B=C=0$ the cubic, after changing the sign of $z$, is the once-punctured torus family $x^2+y^2+z^2-xyz=D$. Chen \cite{Chen} used stable reduction to bound the sizes of Nielsen orbits from below in this family. For cubics arising from generalized cluster algebras, de Courcy-Ireland, Litman and Mizuno \cite{DLM} proved divisibility by $p$ for nontrivial orbits under restrictions on the parameters. Their family also exhibits obstructions from square classes.

Kingsbury-Neuschotz \cite[Theorems 1.1, 1.2, 1.6, 1.7 and 11.1]{KN} studied the four-parameter family with all signs positive. His double-line condition separates the cases of one, two and four large orbits. He obtained the orbit description for fixed integral parameters on a density-one set of primes, and a bound $O_\eps(p^\eps)$ for the complement of the large components for sufficiently large primes. Combining lower bounds with his estimates gives results for all sufficiently large primes in special families, including $A=B=C=0$, $D\ne4$. A subpolynomial remainder alone can still contain orbits of unbounded size. Theorem~\ref{thm:uniform} bounds the entire remainder by an absolute constant, also for the twists in \eqref{eq:twist}.

The two estimates used here concern small invariant sets over the algebraic closure and large invariant sets over the prime field. The power operation on traces is related to the Galois action on braids \cite{Fur} and the trace calculations in \cite{FT}. We construct the required homomorphism separately in each finite quotient. For the large sets we count pairs of points by constructing functions with high order zeros at rational parameters. The final intersection estimate uses the Wronskian method of \cite{Jab} on two quadratic extensions with possibly one common finite branch value.

Two Vieta involutions leave any given coordinate unchanged. We call their product a \emph{rotation} and write $\G^+$ for the group generated by the rotations.

For a nonempty finite $\G^+$-invariant set $\Or$ over $\ol{\F}_p$, put $n=|\Or|$ and let $n_x$ count its points with first coordinate $x$. When $B+C\ne0$ and $n<p$, summation around each rotation cycle gives
\[
 \sum_{P\in\Or}y(P)+\sum_{P\in\Or}z(P)=(B+C)\sum_{x:n_x>0}\frac{n_x}{2+x}.
\]
Each sum involves just one coordinate. Interpreting the coordinates as traces of loops on a four-punctured sphere allows the same exponent on eigenvalues in all three sums. The permutations of the terms may differ. We realize loops around pairs of punctures in a finite quotient by varying two points with different speeds on a rational curve.

The resulting congruences hold at every prime over $p$ in a cyclotomic field. Let $H$ be the largest number of points of $\Or$ in any coordinate fibre. If $2^{14}nH(1+\log(2H))<p$, a bound on the denominators gives an equality over $\C$. If $n\ge2^{33}$, no single trace occurs often enough for the mean square of the left-hand side to reach the lower bound for the right-hand side. We use a quadratic average in the same argument when $A=B=C=0$. We obtain
\[
 n<2^{33}\qquad\text{or}\qquad n\ge p^{3/5-o(1)}
\]
away from the Cayley cubic. For points in an extension of fixed degree the exponent improves to $2/3-o(1)$.

On $S_e$, double lines can give a partition of the nonfixed points into invariant classes. For a $\G$-invariant subset of one class we count pairs with the same first coordinate. Counting points on fibre products of the curves parametrizing rotation cycles gives an upper bound on the variance of $n_x$. On almost all available fibres, the proportions of the class occupied by the subset differ by less than the spacing between distinct fractions with the allowed denominators. They must therefore coincide. The two torus orders $p-1$ and $p+1$, together with invariance under the individual Vieta involutions, imply that the common fraction is zero or one.

The variance estimate leaves $p^{1+o(1)}$ points at most. A maximal rotation period among these points satisfies an intersection inequality on two double covers. This reduces the remainder to $p^{o(1)}$, where the gap estimate applies.

\smallskip
\textbf{Notation.}
Products of maps act from right to left. We may permute the axes together with their coefficients and signs. We use $k=\ol{\F}_p$ for odd $p$, $\mu_m$ for the $m$th roots of unity in the field under discussion, $\ord$ for multiplicative order, $\varphi(m)$ for the number of units modulo $m$ and $\tau(m)$ for the number of positive divisors. The M\"obius function $\mu(m)$ vanishes on multiples of prime squares and equals $(-1)^r$ on products of $r$ distinct primes. Unsubscripted logarithms are natural. We use $U\ll V$ and $U=O(V)$ for $|U|\le C V$ with an absolute constant unless a dependence is indicated. The notation $o(1)$ denotes a quantity tending to zero as $p\to\infty$.

\section{Rotation averages}\label{sec:fibres}

\subsection{Roots of unity}\label{sub:fields}

We collect the field facts needed for the simultaneous change of traces.
Every finite subgroup of the multiplicative group of a field is cyclic. Indeed, let $m$ be the least common multiple of the element orders. For each maximal prime power dividing $m$ take an element whose order contains that power and raise it to the complementary part of its order. The product of the resulting elements of pairwise coprime orders has order $m$, since raising a relation to the product of the other orders tests each factor separately. All elements are roots of $X^m-1$, so these $m$ powers exhaust the group. In $k$, the roots of $X^q-X$ for $q=p^a$ form the field $\F_q$, by the power rule for addition and multiplication and the derivative $-1$. Every finite list in $k$ lies in such a field, since adjoining algebraic elements gives a finite-dimensional vector space over $\F_p$. In particular all nonzero elements have order prime to $p$. For $p\nmid m$ the group $\mu_m$ has $m$ elements by the derivative test. The map $(\Z/m)^\times\to(\Z/d)^\times$ is onto for $d\mid m$. One prescribes the given residue modulo $d$ and the residue $1$ at each prime dividing $m$ but not $d$. For coprime moduli $u,v$ the Euclidean algorithm gives $au+bv=1$, so $r b v+s a u$ combines the residues $r,s$. Repeating gives the assertion.

Let $\Phi_m(X)$ be the product of $X-\zeta$ over all primitive complex $m$th roots. The factorization $X^m-1=\prod_{d\mid m}\Phi_d(X)$ gives integral coefficients by induction and monic division. Each monic rational factor of a monic integer polynomial is integral. Indeed, clear denominators and remove the gcd of the integer coefficients from each factor. The product of the primitive parts is primitive, as reduction at any prime gives a product of nonzero polynomials. Comparison of contents and leading coefficients proves the claim.

Let $f$ be the monic minimal polynomial of a primitive root $\zeta$ and $\ell\nmid m$ a prime. If $\zeta^\ell$ belonged to a different irreducible factor $g$ of $\Phi_m$, we would have $f(X)\mid g(X^\ell)$. Modulo $\ell$ the latter polynomial is $g(X)^\ell$, so $f,g$ would share a factor there, contradicting separability of $X^m-1$. Iterating over the prime factors of any integer prime to $m$ shows that $f=\Phi_m$. Thus $\zeta\mapsto\zeta^j$ defines an automorphism of $\Q(\zeta)$ for every unit $j$ modulo $m$.

Such an automorphism extends to $\C$. Fix a maximal algebraically independent set over $\Q(\zeta)$ pointwise. This defines an automorphism of the resulting rational function field, over which $\C$ is algebraic. Extend the embedding successively to algebraic elements by sending a new element to a root of its transformed minimal polynomial. More explicitly, using the well-ordering form of the axiom of choice, well order $\C$, adjoin elements in this order, skipping those already present, and take unions at limit stages. The same procedure, retaining elements only when transcendental over the preceding field, gives the independent set. The image is algebraically closed, since a complex polynomial splits into linear factors (the minimum-modulus argument is given in Section~\ref{sub:curve}). As $\C$ is algebraic over the image, the extension is onto.

For a finite nonempty $\G^+$-invariant set $\Or\subset S(k)$ put
\[
 n=|\Or|,\qquad H=\max_{i,t}\#\{P\in\Or:x_i(P)=t\}.
\]
For a trace $t\in k$, we call the roots of $W^2-tW+1$ its eigenvalues. Define the trace polynomials by
\[
 T_j(t)=w^j+w^{-j}\qquad(t=w+w^{-1}).
\]
Interchanging the two roots leaves this expression unchanged. Multiplying by $w+w^{-1}$ gives $T_0=2$, $T_1=X$ and $T_{j+1}=XT_j-T_{j-1}$ for $j\ge1$.

\subsection{The size of a fibre}

We first diagonalize a rotation on a plane section. For $x=w+w^{-1}\ne\pm2$, let
\begin{equation}\label{eq:centre}
 Y=\frac{2B-xC}{4-x^2},\qquad Z=\frac{2C-xB}{4-x^2},\qquad
 f_x(X)=(X^2-4)(X^2-AX-D)+B^2-BCX+C^2 .
\end{equation}
Throughout, $f_x$ denotes the polynomial for the first coordinate, and $f_y,f_z$ are defined by cyclic permutation. We use the coordinates
\begin{equation}\label{eq:uv}
 y=Y+u+v,\qquad z=Z-wu-w^{-1}v,\qquad
 uv=\kappa_x:=\frac{f_x(x)}{(4-x^2)^2}.
\end{equation}
Indeed $2Y+xZ=B$, $xY+2Z=C$, and the quadratic part in $y-Y,z-Z$ is $(4-x^2)uv$. Substitution at the centre gives $x^2-Ax-D-(BY+CZ)/2=-f_x(x)/(4-x^2)$. The linear change is invertible since $w\ne w^{-1}$. In these coordinates
\begin{equation}\label{eq:rotation}
 R_z(u,v)=(v,u),\quad R_y(u,v)=(w^{-2}v,w^2u),\quad
 R_zR_y(u,v)=(w^2u,w^{-2}v).
\end{equation}
Every point other than the centre $(u,v)=(0,0)$ thus has period
$m_x=\ord(w^2)$, even when $\kappa_x=0$. A centre on the surface requires $f_x(x)=0$, so there are at most four such $x$.
Call $x$ \emph{regular} if $x\ne\pm2$ and $f_x(x)\ne0$. We use the same convention in the other two directions. The following estimate compares a single fibre with all the fibres in a transverse direction.

\begin{lem}\label{lem:largest}
Every nonempty finite $\G^+$-invariant set satisfies
\[
 H\le 18n^{2/3},\qquad H<n/960\quad\text{if } n\ge 2^{33}.
\]
If the eigenvalue orders of all coordinates divide $N$, then $H\le18\sqrt{n\tau(N)}$.
\end{lem}

\begin{proof}
Choose the axes so that a fibre of size $H$ has constant first coordinate.
Each second coordinate occurs there at most twice by the quadratic equation for the third.
After deleting $\pm2$ and the roots of $f_y$, at least $H/2-6$ distinct regular
second coordinates remain. For each such $y$ the set $\Or$ contains a cycle
of length $m_y$ by \eqref{eq:rotation}. These cycles are disjoint for distinct $y$.

For a period $r$ on a regular fibre, the square of an eigenvalue is a primitive $r$th root.
There are at most $\varphi(r)$ such roots, each with two square roots,
and inversion pairs the latter without fixed points since $y\ne\pm2$.
Thus at most $\varphi(r)$ values of $y$ have period $r$.
For every integer $L\ge1$, counting the levels $0\le j<m_y$ up to $j=L-1$ gives
\[
 n\ge\sum_{j=0}^{L-1}\left(\frac H2-6-\sum_{r=1}^j\varphi(r)\right)
 \ge L\left(\frac H2-6\right)-\frac{L^3-L}{6},
\]
since $\sum_{r=1}^j r=j(j+1)/2$. Hence $H\le12+2n/L+L^2/3$.
For $L=\lfloor n^{1/3}\rfloor\ge n^{1/3}/2$ this gives the first bound.
If $n\ge2^{33}$, take $L=\lfloor3n^{1/3}/2\rfloor\ge(149/100)n^{1/3}$.
As $n^{1/3}\ge2048$, we get
\[
 \frac Hn\le\frac{1}{2048}\left(\frac{12}{2048^2}+\frac{200}{149}+\frac34\right)<\frac1{960}.
\]
Under the divisibility hypothesis the period $m_y$ of every regular fibre meeting $\Or$ divides $N$.
For real $L>0$, at most $L\tau(N)$ regular values have period at most $L$,
and at most $n/L$ have larger period. Therefore
$H/2-6\le L\tau(N)+n/L$. Taking $L=\sqrt{n/\tau(N)}$
gives $H\le12+4\sqrt{n\tau(N)}\le18\sqrt{n\tau(N)}$.
\end{proof}

\subsection{Sums of one-variable functions}\label{sub:averages}

Suppose that $0<n<p$ and $S$ is not the Cayley cubic. Write $n_x$ for the size of the fibre $\Or_x$ with first coordinate $x$. Until the end of Section~\ref{sec:small}, sums over $x$ run through values with $n_x>0$. We seek an identity
\begin{equation}\label{eq:identity}
 U=F\sum_x\frac{n_x}{L_x},
\end{equation}
with $F\ne0$, $U$ a sum of separate functions of $y$ and $z$, and $L_x$ a nonvanishing function of $x$. This separation will let us replace each trace by the sum of the corresponding powers of its eigenvalues.

\textbf{Case 1. At least one of $A,B,C$ is nonzero.}
After renaming coordinates we may fix $s=\pm1$ such that $F=B+sC\ne0$. On a fibre of $\Or$ with first coordinate $x$, the rotation $R_zR_y$ permutes the pairs $(y,z)$ according to
\[
 y'=B-xz-y,\qquad z'=C-xy'-z .
\]
Summing the two equations over the fibre gives
\[
 (2+sx)\sum_{\Or_x}(y+sz)=n_x(B+sC),
 \qquad \Or_x=\{P\in\Or:x(P)=x\}.
\]
Since $0<n_x<p$, the value $-2s$ cannot occur. Thus \eqref{eq:identity} holds with
\begin{equation}\label{eq:first}
 U=\sum_{\Or}(y+sz),\qquad F=B+sC,\qquad L_x=2+sx .
\end{equation}

\textbf{Case 2. $A=B=C=0$.}
Here $D\ne4$. To obtain a single identity valid also at $x=0$ and $x=\pm2$, put $g(y,z)=(2-x^2)y^2-xyz$. For $y'=-xz-y$ and $z'=-xy'-z$ one has
\begin{align*}
 g(y',z')&=2y^2+3xyz+x^2z^2,\\
 g(y,z)-g(y',z')&=-x^2(y^2+z^2)-4xyz\\
 &=(4-x^2)(y^2+z^2-4)-4(D-4).
\end{align*}
The last equality uses \eqref{eq:surface}. The difference sums to zero on each fibre. At $x=\pm2$ this would give $4n_x(D-4)=0$, impossible since $0<n_x<p$. Dividing by $4-x^2$ and summing over the fibres gives \eqref{eq:identity} with
\begin{equation}\label{eq:second}
 U=\sum_{\Or}(y^2+z^2-4),\qquad F=4(D-4),\qquad L_x=4-x^2 .
\end{equation}

The derivation of \eqref{eq:first} uses the rotation equations, and that of \eqref{eq:second} also uses the cubic equation with $A=B=C=0$. In both cases the same argument applies to a rotation-invariant list of points on the corresponding surface, counted with multiplicity, whenever the denominators are nonzero.

\section{Conjugate identities from moving punctures}\label{sec:power}

\subsection{Realization by matrices}

Use the three ordered positive meridians on the punctured plane constructed in Section~\ref{sub:motion}. They freely generate its fundamental group, and their product goes around all three punctures. A representation in $\SL_2(k)$ is given by their images $M_1,M_2,M_3$. Denote their traces by $a,b,c$ and the trace of the product by $d$. These are the four boundary traces on the four-punctured sphere, since inversion in $\SL_2$ preserves the trace. The parameters of the associated cubic are
\begin{equation}\label{eq:fricke}
 (A,B,C)=(ab+cd,bc+ad,ac+bd),\qquad
 D=4-a^2-b^2-c^2-d^2-abcd .
\end{equation}
We need this description for arbitrary parameters and for singular points as well.

\begin{lem}\label{lem:trace}
Every quadruple in $k^4$ has a preimage under \eqref{eq:fricke}. For any such preimage, the points of $S(k)$ are exactly the triples $(x,y,z)$ obtained from $M_1,M_2,M_3\in\SL_2(k)$ by
\begin{equation}\label{eq:seven}
 \begin{aligned}
 (a,b,c,d)&=(\tr M_1,\tr M_2,\tr M_3,\tr(M_1M_2M_3)),\\
 (x,y,z)&=(\tr(M_1M_2),\tr(M_2M_3),\tr(M_1M_3)).
 \end{aligned}
\end{equation}
These seven traces determine the trace of every word in the matrices and their inverses.
\end{lem}

\begin{proof}
We first recover the boundary traces, then realize the seven traces by matrices and finally reduce traces of arbitrary words to these seven.

\textbf{Step 1. Boundary traces.}
Write $U=A^2+B^2+C^2$ and
$(q_1,q_2,q_3,q_4)=(A+B+C,A-B-C,-A+B-C,-A-B+C)$.
Choose a root $s$ of
\[
 \prod_{i=1}^4(s+2q_i)=\big[s^2-4U+32(4-D-s)\big]^2 .
\]
Since $\sum_i q_i=0$, the quartic terms cancel and the difference has leading term $64s^3$, so a root exists. We choose square roots $\ell_i$ of $s+2q_i$ whose product is the expression in brackets. If some $\ell_i=0$, the product condition holds automatically. We set
\[
 H_4=\begin{pmatrix}
 1&1&1&1\\1&1&-1&-1\\1&-1&-1&1\\1&-1&1&-1
 \end{pmatrix},
 \qquad
 (a,b,c,d)^{\mathsf t}=\tfrac14 H_4^{\mathsf t}(\ell_1,\ell_2,\ell_3,\ell_4)^{\mathsf t}.
\]
Since $H_4H_4^{\mathsf t}=4I$, we have $a^2+b^2+c^2+d^2=s$. Squaring the four entries of $H_4(a,b,c,d)^{\mathsf t}$ gives $s+2q_i$ with $A,B,C$ replaced by $ab+cd,bc+ad,ac+bd$. Adding the first square to each of the other three recovers the corresponding pairing by subtracting $2s$ and dividing by $4$. Moreover
\[
 \prod_i\ell_i=((a+b)^2-(c+d)^2)((a-b)^2-(c-d)^2)
 =(a^2+b^2-c^2-d^2)^2-4(ab-cd)^2.
\]
Since $U=\sum_{i<j}v_i^2v_j^2+6abcd$ for $(v_1,v_2,v_3,v_4)=(a,b,c,d)$, this equals $s^2-4U+32abcd$. Comparing with the chosen product gives $D=4-s-abcd$.

\textbf{Step 2. Matrix realization.}
Let $(a_1,a_2,a_3)=(a,b,c)$ and $(t_{12},t_{23},t_{13})=(x,y,z)$. Define a symmetric matrix $G$ by
\[
 G_{ii}=a_i^2/4-1,\qquad G_{ij}=t_{ij}/2-a_i a_j/4\quad(i<j).
\]
Write $M_i=a_iI/2+U_i$ with $\tr U_i=0$. For any $2$ by $2$ matrix $M$, multiplication of entries gives $M^2-(\tr M)M+(\det M)I=0$. Thus $U_i^2=-\det(U_i)I$ and $\det M_i=a_i^2/4+\det U_i$. The determinant and pair conditions specify $G$ as the Gram matrix for the form $\tr(UV)/2$. In the basis $\operatorname{diag}(1,-1), E_{12}, E_{21}$, with $E_{ij}$ the matrix units, this form has first entry $1$ and remaining block $\left(\begin{smallmatrix}0&1/2\\1/2&0\end{smallmatrix}\right)$, with other entries zero. A nonzero symmetric form in odd characteristic has a vector of nonzero norm, since otherwise polarizing the norm would give the zero form. Split off its orthogonal complement and repeat, leaving a zero block when necessary. This diagonalizes both forms by congruence. Scale an orthonormal basis of the traceless space by square roots of the diagonal entries of diagonalized $G$, including zeros, and undo the change of basis.

For traceless $U,V$, expanding $(U+V)^2$ gives $UV+VU=\tr(UV)I$. Hence $\tr(U_1U_2U_3)$ is alternating and trilinear. It takes value $1$ on the displayed basis, whose Gram determinant is $-1/4$. A change with matrix $P$ multiplies the triple product trace by $\det P$ and the Gram determinant by $(\det P)^2$, including when $\det P=0$. Thus $\tr(U_1U_2U_3)^2=-4\det G$. Using
\[
 \det G=G_{11}G_{22}G_{33}+2G_{12}G_{13}G_{23}
 -G_{11}G_{23}^2-G_{22}G_{13}^2-G_{33}G_{12}^2
\]
gives
\begin{align*}
 \tr(M_1M_2M_3)&=(ay+bz+cx-abc)/2+\tr(U_1U_2U_3),\\
 \big[d-(ay+bz+cx-abc)/2\big]^2+4\det G
 &=x^2+y^2+z^2+xyz-Ax-By-Cz-D .
\end{align*}
Thus every triple of matrices gives a point of the surface. Conversely, for a point of the surface, changing all three $U_i$ to $-U_i$ if necessary gives the prescribed trace $d$.

\textbf{Step 3. Traces of words.}
We remove inverses using $M^{-1}=(\tr M)I-M$. For two matrices the identity
\[
 VU=-UV+(\tr U)V+(\tr V)U+
       \big(\tr(UV)-\tr(U)\tr(V)\big)I
\]
comes from the quadratic matrix identity for $U+V$ after subtracting the identities for $U,V$, using $\det(U+V)-\det U-\det V=\tr U\tr V-\tr(UV)$ by expansion. Applying this identity at an adjacent inversion gives one word of the same length with one fewer inversion, together with shorter words. Once the indices are in nondecreasing order, we use the same quadratic identity to reduce squares. The traces of the remaining words occur in \eqref{eq:seven}, apart from $\tr I=2$.
\end{proof}

\subsection{The identities to be lifted}\label{sub:powerstatement}

Choose boundary traces as in Lemma~\ref{lem:trace}. In Case 2 of Section~\ref{sub:averages} we take $a=b=c=0$ and $d^2=4-D$. Let $M$ be an even integer prime to $p$ divisible by the eigenvalue orders of the boundary traces and of all coordinates in $\Or$. For each $j\in(\Z/M)^\times$ put
\[
 (a_j,b_j,c_j,d_j)=(T_j(a),T_j(b),T_j(c),T_j(d)),
\]
and compute $A_j,B_j,C_j,D_j$ from these four traces by \eqref{eq:fricke}. Since the eigenvalues lie in $\mu_M$, we may use any positive representative of $j$ as the exponent.

\begin{prop}\label{prop:power}
Let $\Or$ be a nonempty finite $\G^+$-invariant set on a non-Cayley surface, with $n<p$. For every $j\in(\Z/M)^\times$ the first identity below holds in Case 1 of Section~\ref{sub:averages} and the second in Case 2.
\begin{align}
 \sum_{\Or}\big(T_j(y)+sT_j(z)\big)
   &=(B_j+sC_j)\sum_x\frac{n_x}{2+sT_j(x)},\label{eq:powerone}\\
 \sum_{\Or}\big(T_j(y)^2+T_j(z)^2-4\big)
   &= -4d_j^2\sum_x\frac{n_x}{4-T_j(x)^2}.\label{eq:powertwo}
\end{align}
\end{prop}

The denominators remain nonzero because $T_j$ fixes $2$ and $-2$ and has inverse $T_{j^{-1}}$ on these traces. The three transformed coordinates of a point need not satisfy the cubic with parameters $A_j,B_j,C_j,D_j$. To realize the three sums on this cubic, we will reorder the values of each coordinate separately.

\subsection{Moving the middle puncture}\label{sub:motion}

Use the spaces
\[
 B_0=\C\setminus\{0,1\},\qquad
 V_0=\{(t,v):t\in B_0,\ v\in\C\setminus\{0,t,1\}\}.
\]
We compose paths from right to left. A meridian follows an access path, goes once counterclockwise around a puncture in a small circle and returns by the reversed path. A change of access path conjugates the loop. Write $G=\pi_1(V_0,(1/4,2))$, the group of based loops modulo based homotopy, and let $K$ denote the group of the fibre over $1/4$.

We record the elementary topological facts used below, also for a plane with finitely many further points deleted from the base and a finite set of further punctures moving locally as distinct continuous functions of $t$. Rotate the plane so that the base point and the punctures have distinct real parts. Subtract from the imaginary part a piecewise linear function of the real part taking these points to the real axis. Push the punctured interiors of disjoint small discs about the holes radially onto their circles, keeping the base point outside the discs. In each vertical line compress every remaining interval linearly to the point of that interval closest to the real axis. This deformation is continuous even at the ends of the disc diameters, where the semicircle heights tend to zero. The resulting graph consists of the intervening real segments, the two rays and both semicircles at each hole. The lower semicircles and the real portions form a tree.

A meridian reached along the tree goes around one circle positively and returns along the tree. These loops freely generate. To see this, take copies of the tree indexed by reduced words in the circle symbols and their inverses. For each symbol join the right endpoint of its gap in a copy to the left endpoint in the copy obtained by appending the symbol and cancelling inverse neighbours. Project this joining edge onto the upper semicircle. Each small star lifts to disjoint copies, and the new graph is a tree, since the graph of reduced words is connected and deleting the last letter is the unique step towards a shorter word. Paths lift uniquely and homotopies lift by subdividing the parameter square into rectangles mapping into evenly covered neighbourhoods. A lifted loop ends in the copy indicated by its crossings, and following the corresponding meridians has the same endpoint. Two lifted paths with the same endpoints deform to one another relative to those endpoints by contraction in the tree. This proves generation and freeness, recording the letters in order of traversal. The lifting argument also contracts any disc with constant boundary relative to its boundary. Lift from the centre by paths in the disc, using homotopies between those paths for independence. The lifted boundary is constant and contraction towards its vertex fixes it. All initial deformations fix the chosen base point.

Projection to $t$ gives a split extension
\begin{equation}\label{eq:split}
 1\longrightarrow K\longrightarrow G\longrightarrow\pi_1(B_0,1/4)\longrightarrow1 .
\end{equation}
Indeed, small motions of punctures extend to homeomorphisms of the plane. In disjoint discs translate each centre by its displacement times a radial cutoff, equal to one near the centre and zero at the boundary. For small displacements the added function has Lipschitz constant less than one, so iteration solves uniquely for the inverse. These maps transport a family over any compact homotopy, subdividing the time interval so that successive puncture sets are matched in disjoint discs of uniformly small radius. The transport is the identity where the base is stationary. Hence a loop projecting to a null loop deforms into a fibre, by lifting a contraction of its projection. If a fibre loop bounds a disc upstairs, contract the projected disc relative to its boundary by the preceding tree argument and lift this deformation of the disc. The loop then bounds in the fibre. Finally $v=1+\max |u|$, with $u$ running over the punctures, is a section. This proves \eqref{eq:split} and its version with additional punctures. Paths to other base points identify the groups up to inner automorphisms.

Use the lower access paths just described for $X_1,X_2,X_3$ in $K$ in increasing order of punctures. In the product $X_1X_2X_3$ the rightmost circle is traversed first. Cancelling the returns along the lower arcs against outgoing paths leaves the upper arcs going left and the lower arcs going right, giving the positive outer boundary. The same cancellation for a consecutive pair gives a loop around that pair up to conjugacy. Separate overlapping access paths slightly below the axis by a deformation. A half twist in a disc about two neighbours exchanges the punctures. In polar coordinates about the midpoint take $\theta\mapsto\theta+\pi\chi(r)$, with $\chi$ decreasing from one near the two punctures to zero near the disc boundary. The lower access arc $\theta=-\pi\chi(r)$ to the left puncture goes to the radial access arc to the right one. The remaining access paths may be kept outside the disc. The boundary product stays fixed. Thus on meridians this motion, with the labels restored, gives
\begin{equation}\label{eq:artin}
 H_i(X_i)=X_{i+1},\qquad H_i(X_{i+1})=X_{i+1}^{-1}X_iX_{i+1}
 \quad(i=1,2)
\end{equation}
and fixes the other generator. Its square is the motion of the middle point once around the corresponding neighbour, up to orientation. In fact, for two points in a disc the midpoint at a fixed difference ranges over a convex lens, and the nonzero differences form a punctured disc. The midpoint can be deformed to the disc centre in every such lens. Radial retraction of the difference to a circle then shows that its winding determines the motion up to homotopy. The base generators can be taken to be the positive circles centred at $0$ and $1$ through $1/4$. Each can be shrunk to an ordinary meridian along the real segment from the base point without crossing the other puncture. Lifting the two generating motions of the base and carrying a fibre loop around them therefore gives conjugation on $K$ acting as $H_1^2,H_2^2$ or their inverses, modulo inner automorphisms of $K$. The conjugation description follows by tracing the boundary of the square swept out by the moving loop.

We also use the interchange of the second and third labels on $V_0$,
\begin{equation}\label{eq:swap}
 (t,v)\longmapsto (1/t,v/t).
\end{equation}
Its action, with the base point returned from the exchanged configuration along the half twist of \eqref{eq:artin}, induces $H_2$ on $K$ up to inner automorphisms. Indeed, allow the three points $u_1,u_2,u_3$ to move before normalizing. Subtract $u_1$ and divide by $u_3-u_1$ in all four positions. This identifies the space of ordered configurations with $\C\times\C^\times\times V_0$, with the first two factors recording $u_1,u_3-u_1$. The interchange upstairs descends to \eqref{eq:swap}. Projecting the half twist and its moving arcs gives the same fibre action, since loops in the first two factors commute with fibre loops. In particular it carries the conjugacy class in $G$ of $X_1X_2$ to that of $X_1X_3$.

\subsection{Finite permutations on a punctured line}\label{sub:curve}

\begin{lem}\label{lem:curve}
Let $U$ be the complex $v$-line with finitely many points removed.
Every action of $\pi_1(U)$ on $d$ letters is realized by continuation of the
roots of a monic separable polynomial in $\C(v)[H]$ of degree $d$.
More precisely, on deleting finitely many further points, the roots
can be labelled at a base point so that their monodromy is the restriction
of the given action, with base points identified by a path.
\end{lem}

\begin{proof}
We first record the analytic facts used in the construction.
Write $\partial_{\bar z}=(\partial_x+i\partial_y)/2$ for $z=x+iy$.
For a smooth function $f$ with $\partial_{\bar z} f=0$ on an annulus about zero,
\[
 a_n=r^{-n}\int_0^{2\pi} f(re^{i\theta})e^{-in\theta}\,\frac{d\theta}{2\pi}
 \qquad(n\in\Z)
\]
is independent of $r$ there. Indeed,
$r\partial_r f=-i\partial_\theta f$, and integration by parts cancels
the derivative of $r^{-n}$. Thus $f(z)=\sum_{n\in\Z}a_nz^n$.
To check this, on each circle two integrations by parts give
$|a_n|r^n=O_r(|n|^{-2})$ for $n\ne0$. The continuous difference from the
series has all Fourier coefficients zero. Its convolutions with
$N^{-1}|\sum_{j=0}^{N-1}e^{ij\theta}|^2$ vanish and converge uniformly to it,
since these kernels are nonnegative, have mean one and tend uniformly to
zero off every neighbourhood of zero by the geometric sum formula.
The coefficient formula at two radii bounds both tails geometrically on
every intervening closed subannulus strictly between them.
A bound $O(r^{-m})$ at zero removes the terms $n<-m$ by taking $r\to0$.
In particular a bounded puncture is removable, and a nonzero holomorphic
germ has a first nonzero Taylor coefficient. This gives uniqueness of
continuation along overlapping discs. Likewise an entire function of
growth $O(r^m)$ at infinity is a polynomial of degree at most $m$ by
taking $r\to\infty$. Subtracting the principal parts at its finite poles
therefore makes a meromorphic function on the sphere a polynomial.

Simple roots vary holomorphically with the coefficients. Indeed a
nonconstant complex polynomial has a root, since at a minimum of its
modulus a nonzero value could be decreased by directing the first
nonconstant Taylor term against it. Such a minimum exists by growth
at infinity. For a polynomial $P$ and a positively oriented circle
avoiding its zeros, the two integrals
\[
 \frac1{2\pi i}\int z^j\frac{P'(z)}{P(z)}\,dz\qquad(j=0,1)
\]
give the number and sum of enclosed roots with multiplicities. Factor
$P$ and expand each $1/(z-a)$ in a geometric series about the centre of
the circle, according as $a$ lies inside or outside. For a circle
isolating a simple root the first integral stays one under a small
perturbation by continuity. The second integral gives that root and
is holomorphic in the coefficients by expansion of the reciprocal
in a uniformly convergent geometric series.

\smallskip
\textbf{The covering.}
Cut the plane along parallel half-lines from the punctures, choosing
a direction in which the perpendicular projections of their initial
points are distinct and the cuts avoid the base point. The slit plane is simply connected, since a loop
can be translated parallel to the cuts in the reverse direction into
a half-plane beyond their initial points and contracted there.
Glue $d$ copies across the banks of each cut by the assigned permutation
for a positive meridian accessed in the slit plane, using the inverse
for the reverse crossing. Every loop admits a polygonal perturbation crossing the cuts transversally finitely many times, since it stays a positive distance from the punctures. Between crossings insert paths to the base point in the slit plane and their reverses. Each resulting loop deforms to a meridian or its inverse by sliding its crossing along the cut and deforming the access paths in the slit plane. Thus lifting paths
permutes the sheets as prescribed. Near every puncture, including
infinity, cut a small punctured coordinate disc anew along a single radius.
It is a rectangle in logarithmic polar coordinates. Lifting paths from
one point trivializes the covering on the rectangle, since any two such
paths with the same endpoints are homotopic there. Gluing its two banks
therefore joins $e$ successive slit discs for each permutation cycle of length $e$. With $s$ a coordinate vanishing at the puncture, the
successive determinations of $s^{1/e}$ give a single coordinate $z$
on this punctured disc upstairs. Fill it by $z=0$, with $s=z^e$.
Each orbit of letters gives one connected compact Riemann surface. Indeed the complement of smaller discs
downstairs is compact and covered by finitely many closed discs
inside evenly covered neighbourhoods, and the added closed discs
upstairs are compact.

\smallskip
\textbf{A function with one pole.}
On one such component $X$ choose a point $P$ above a value in $U$.
We construct a meromorphic function with a pole at $P$ and holomorphic
elsewhere. A continuous form of type $(0,1)$ is locally
$\alpha_i\,d\bar z_i$ with coefficients transforming by equality of
these expressions. Write $\bar\partial h=(\partial_{\bar z_i}h)d\bar z_i$.
Use finitely many coordinate discs and smaller relatively compact
subdiscs still covering $X$. The maximum of the suprema of the local
coefficients on the closed subdiscs makes the space $\mathcal B$ of
continuous forms complete, since uniform limits agree on overlaps.
Choose smooth nonnegative functions $\phi_i$ supported compactly in
the discs with $\sum_i\phi_i=1$, and smooth cutoffs $\psi_i$ compactly
supported there, equal to one near $\operatorname{supp}\phi_i$.
For instance take radial bumps positive on the smaller discs and
divide by their sum. Radial cutoffs interpolating between one and
zero are obtained from $b(t)/(b(t)+b(1-t))$, where $b(t)=e^{-1/t}$
for $t>0$ and $b(t)=0$ otherwise.

For smooth compactly supported $f$ in the plane put
\[
 Cf(z)=\frac1\pi\int_{\C}\frac{f(z-w)}{w}\,dA(w)
\]
with $dA$ ordinary area. Since $1/|w|$ is locally integrable,
all derivatives on compact sets may be taken on $f$ under the integral.
Using $\partial_{\bar z}f(z-w)=-\partial_{\bar w}f(z-w)$ gives
\[
 \partial_{\bar z}Cf(z)=
 -\frac1{2\pi}\int_0^\infty\int_0^{2\pi}
 \left(\partial_r+\frac{i}{r}\partial_\theta\right)
 f(z-re^{i\theta})\,d\theta\,dr=f(z).
\]
The angular derivative integrates to zero and the radial integral
uses the values at zero and infinity. On smooth forms set
$T\alpha=\sum_i\psi_i C(\phi_i\alpha_i)$ in the respective coordinates,
extending the inputs and the cutoff outputs by zero. Then
\[
 \bar\partial T\alpha=\alpha+K\alpha,\qquad
 K\alpha=\sum_i(\bar\partial\psi_i) C(\phi_i\alpha_i).
\]
The integration kernels in $K$ are smooth, since the supports of
$\bar\partial\psi_i$ and $\phi_i$ are disjoint. Consequently $K$
maps $\mathcal B$ into smooth forms and admits finite rank
approximations in operator norm. In each chart subdivide the compact
integration region into sets of small diameter, freezing the smooth
kernel in its integration variable on each set and integrating the
input coefficient exactly. Uniform continuity bounds the error by
a quantity tending to zero times the norm of the input, since changes
of coordinates are bounded on the relevant compact overlaps.

Choose a finite rank map $K_0$ with $\|K-K_0\|<1$. The geometric series
in $K_0-K$ inverts $I+K-K_0$, so
$\mathcal B=(I+K)\mathcal B+\operatorname{im} K_0$.
In a coordinate $z$ centred at $P$, take a smooth cutoff $\chi$
supported in the disc and equal to one near $P$. The forms
$\bar\partial(\chi z^{-m})$, $m\ge1$, extend by zero across $P$.
Their images in $\mathcal B/(I+K)\mathcal B$ are linearly dependent.
Thus some nonzero finite principal part $L(z)=\sum_{m\ge1}c_m z^{-m}$
satisfies $\bar\partial(\chi L)=(I+K)\beta$ for a continuous form
$\beta$. Then $\beta=\bar\partial(\chi L)-K\beta$ is smooth.
It follows that $h=\chi L-T\beta$ is holomorphic off $P$ and
$h-L$ is holomorphic near $P$, as required.

\smallskip
\textbf{The polynomial.}
Fix an ordinary value away from the projections of the poles. The germs of $h$ there on distinct sheets of this component are distinct.
Otherwise continue two equal germs along a path taking the first
sheet to $P$. The second ends at a different point in the same
unramified fibre, where $h$ is regular, contradicting equality on a
punctured neighbourhood. One may take a path projecting to a polygonal path, by transitivity on the
component. If the projection meets the final value earlier, detour
around it in a small evenly covered disc. This leaves the endpoint
sheets unchanged.
Add a constant to the function on each successive component to
separate its germs from those on the preceding components. Each pair
forbids at most one constant. Write $h_1,\ldots,h_d$ for all the
resulting germs at an ordinary value. The coefficients of
$\prod_{i=1}^d(H-h_i)$ are single-valued. At each exceptional value
their growth is bounded by a power of $|s|^{-1}$ by the local formula
$s=z^e$ and the finite pole orders. They are therefore meromorphic on
the sphere, hence rational. The discriminant is nonzero because the
germs are distinct. Deleting its zeros and the coefficient poles gives
the asserted action on the roots.
\end{proof}

\subsection{Finite quotients and algebraic functions}\label{sub:finite}

For a polynomial with distinct roots on an open set, continuation of the roots along loops gives a permutation representation, called its monodromy. Covering a path by simple-root neighbourhoods gives continuation. Subdividing a homotopy square into such neighbourhoods proves homotopy invariance.

\begin{lem}\label{lem:spread}
Let $\tau_0:G\to Q$ be a homomorphism to a finite group. On a set $W\subset V_0$ obtained by deleting the zero set of a nonzero polynomial in $t,v$, the restriction of $\tau_0$ factors through the monodromy of a monic polynomial in $Z$ over $\C[t,v]$ with distinct roots on $W$. We use a path from the original base point when restricting a representation.
\end{lem}

\begin{proof}
Choose a transcendental $t_0$ in $(0,1)$, which exists since the algebraic numbers are countable. Represent $Q$ faithfully by its left translations. On the fibre over $t_0$, apply Lemma~\ref{lem:curve} to the resulting permutations, using a path to this fibre to transport the representation. Write $P(v,Z)$ for the polynomial obtained.

From the finitely many complex coefficients of the numerators and denominators in $P$ choose a maximal algebraically independent subset $c$ over $\Q(t_0)$. The other coefficients generate a finite extension of $\Q(c,t_0)$. In characteristic zero an irreducible polynomial has distinct roots since it is coprime to its derivative. Adjoining one root extends any embedding into an algebraically closed field in as many ways as the degree, by substitution at each root. A tower thus has as many embeddings over its base as its total degree. A linear combination of the generators with coefficients $1,h,h^2,\ldots$ separates all embeddings for some integer $h$, since each pair forbids only finitely many $h$. Its degree is at least the number of distinct images, hence it generates the extension.

Write the coefficients as polynomials in this generator over $\Q(c,t_0)$. Replace $t_0$ by $t$ in these expressions and in the monic minimal polynomial of the generator. This substitution gives a field isomorphism on rational functions since $t_0$ is transcendental over $\Q(c)$. At $t=t_0$ the generator has distinct branches and one recovers $P$ on the chosen branch. For every branch $z$ of the generator take all roots $w$ of the resulting polynomial in $Z$. At $t_0$ its denominators and discriminant are nonzero as rational functions of $v$ on each branch, by conjugacy. Encode the pairs by $z+h w$ with an integer $h$ separating all pairs at one ordinary $(t_0,v_0)$. The product of the corresponding linear factors is over $\Q(c)(t,v)$, by symmetry first in the roots $w$ and then in the roots $z$. Indeed one reduces symmetric polynomials to elementary symmetric polynomials by cancelling the lexicographic leading monomial. For decreasing exponents $a_i$ use powers $a_i-a_{i+1}$ of the successive elementary symmetric polynomials, ending with $a_{\rm last}$. Each cancellation decreases the monomial at bounded degree. For symmetric rational functions first multiply through by the product of all permuted denominators.

Remove poles, collisions and discriminant zeros, taking products of the denominators and discriminants over all branches. We can restrict to a punctured base plane over which all removed points vary in the fibres as distinct local functions. Take the square-free part in $v$ of the product of the excluded equations, including $v,v-1,v-t$. Exclude poles, zeros of leading coefficients, vertical factors and zeros of the resulting discriminant in $t$. This first list of exclusions can be taken over $\Q(c)$, by using a derivative and polynomial division over $\Q(c)(t)$. Thus $t_0$ survives. Denote the monodromy of the encoded pairs by $\rho$. On the punctured fibre at $t_0$, $\ker\rho\subseteq\ker\tau_0$, since fixing all pairs fixes the roots of the chosen branch.

Let $s$ be the section of this smaller bundle given in Section~\ref{sub:motion}, and choose a path in the fibre to its value if needed. Apply Lemma~\ref{lem:curve} on the base to the two finite actions $\rho\circ s_*$ and $\tau_0\circ s_*$ together, where $s_*$ lifts loops along $s$. Use the product of their permutation sets with the componentwise action. A loop trivial in both $\rho$ and this additional action belongs to $\ker\tau_0$. Indeed, remove the section lift of its projection, trivial under both $\rho$ and $\tau_0$. What remains belongs to the fibre group by \eqref{eq:split}, where the kernel inclusion applies. This kernel inclusion persists on restricting past the additional bad base values of the new polynomial. If they include $t_0$, first move the base point along a path in the first bundle, conjugating both representations, and then restrict. Combine the two root lists by shifting one by a constant to separate them at one ordinary point and multiplying the polynomials. Multiplying every root by a common polynomial denominator makes the coefficients polynomial. Deleting its zeros and the new discriminant gives $W$ and the required factorization.
\end{proof}

Take $W$ over a finitely punctured base as in the proof, deleting any further bad vertical fibres. The deletions by operations on polynomials commute with automorphisms of $\C$. The resulting space is path connected, by joining points in their fibres to the section.

\begin{lem}\label{lem:transport}
For a positive integer $M$, $j\in(\Z/M)^\times$ and $\tau_0:G\to Q$ as above, there are a positive integer $J\equiv j\bmod M$ coprime to $|Q|$ and a homomorphism $\tau_1:G\to Q$ such that
\[
 \tau_1(w)\ \text{is conjugate in }Q\text{ to }\ \tau_0(w)^J
 \quad\text{for }w=X_1,X_2,X_3,X_1X_2X_3,X_1X_2,X_2X_3,X_1X_3 .
\]
\end{lem}

\begin{proof}
Let $P$ now be the polynomial of Lemma~\ref{lem:spread}, of degree $a$, and write $\tau_0|_{\pi_1(W)}=\psi\circ\rho$ with $\rho$ its root action and $\psi$ defined on the image $D_0\le S_a$. Put $N=a!$ and take $J$ as above, coprime also to $N$. Choose an automorphism $\sigma$ of $\C$ carrying $\zeta_N=\exp(2\pi i/N)$ to $\zeta_N^h$, where $hJ\equiv1\bmod N$. Section~\ref{sub:fields} gives these choices. Superscript $\sigma$ on equations and parametrizations means applying $\sigma$ to their coefficients.

\smallskip
\emph{Numbering the roots.}
Use the numbering $r=(r_1,\ldots,r_a)$ at the ordinary base point defining $\rho$ and continue it along all paths in $W$. At each point let $\mathcal A$ be the resulting set of numberings. In independent variables $L_1,\ldots,L_a,Z$, form
\[
 P_{\mathcal A}=\prod_{b\in\mathcal A}
       \left(Z-\sum_{i=1}^a L_i b_i\right).
\]
Each coefficient is single-valued and holomorphic on $W$. Its growth is bounded by $C(1+|t|+|v|)^m$ for some integer $m$, since a root of a monic polynomial is bounded in modulus by one plus the maximum absolute coefficient, by summing the geometric series of lower powers. For all but finitely many fixed $t$, the coefficient extends across the finite missing set of $v$ and is a polynomial of degree at most $m$ by the Laurent estimate of Section~\ref{sub:curve}. Applying the same argument on $m+1$ distinct ordinary horizontal lines $v=v_i$ and interpolating in $v$ gives a polynomial in $t,v$. Equality extends to all of $W$ by continuity.

The product for all numberings is symmetric in the roots. The separate orbit products factor it. After applying $\sigma$ these factors partition the numberings of the roots of $P^\sigma$ on $W^\sigma$, since distinct numberings give distinct linear forms. Each factor is stable under continuation, since its distinct linear forms are locally separated and the choice of a subset in a local numbering is locally constant. Each factor is one orbit. A finer splitting would give polynomial orbit products by the preceding argument and hence, by $\sigma^{-1}$, a finer splitting of the original orbit. The permutations of positions preserving $\mathcal A$ form exactly $D_0$, since at the initial point $\mathcal A=\{(r_{g(i)})_i:g\in D_0\}$. The stabilizer of $P_{\mathcal A}$ under reordering the variables $L_i$ is unchanged by $\sigma$. Therefore numbering the conjugate roots by any member of the corresponding orbit gives the same monodromy group $D_0$. Denote its representation by $\rho'$.

\smallskip
\emph{Loops on arcs.}
Take an arc $\gamma(s)$ given by rational functions with complex coefficients, taking values in $W$ for $0<|s|\ll1$. Let $g$ be the permutation around a positive circle in $s$ with a continued numbering in $\mathcal A$. Put $s=u^N$. The roots become single-valued on a punctured disc because $g^N=1$. The root bound gives at most a pole at zero. Write the Laurent series as $b_i(u)$, so
\[
 b_i(\zeta_N u)=b_{g(i)}(u).
\]
Applying $\sigma$ coefficientwise gives formal Laurent roots along $\gamma^\sigma$. They are exactly the convergent roots there, since the same substitution on that arc gives $a$ distinct convergent Laurent roots, exhausting all the roots in the formal Laurent field. The identity for $P_{\mathcal A}$ puts their numbering in the specified conjugate orbit. Hence the new permutation $g'$ satisfies $(g')^h=g$ in these numberings. Changing paths to the starting points affects only conjugacy within $D_0$. We obtain
\begin{equation}\label{eq:arcpower}
 \psi\rho'(\gamma^\sigma)\ \sim_Q\ \tau_0(\gamma)^J ,
\end{equation}
where we evaluate on a small circle and $\sim_Q$ denotes conjugacy in $Q$.

\smallskip
\emph{Filling the extra punctures.}
First fill the extra fibre punctures over the smaller base of $W^\sigma$. The map on fundamental groups is onto with kernel normally generated by the corresponding meridians. The base is unchanged, so by \eqref{eq:split} a kernel element is in the fibre group, and on that free group filling holes kills precisely their generators and conjugates. These meridians are circles on arcs $(t_*,v_*+s)$ whose inverse conjugates under $\sigma$ contract in $V_0$. Thus \eqref{eq:arcpower} kills them under $\psi\rho'$.

Now fill each extra base puncture $t_*$. The section $v=1+\max(1,|t|)$ of $V_0$ extends across it. In the split product the fibre group stays unchanged, so the remaining kernel is normally generated by section lifts of the extra base meridians. Such a lift is freely homotopic above a small punctured disc to $(t_*+s,v_*)$ with $v_*$ constant, different from $0,1,t_*$ and chosen so the arc avoids the deleted equations for small nonzero $s$. Indeed, join the limiting section value to $v_*$ in the central fibre. The compact path misses all three moving punctures on a sufficiently small disc, and a short segment joins the moving section value to its limit. The inverse conjugate arc contracts in $V_0$. This proves descent to a homomorphism $\tau_1:G\to Q$.

\smallskip
\emph{The seven words.}
Use arcs over $\Q$, so that $\gamma^\sigma=\gamma$. For the three individual punctures and infinity vary $v$ alone at an ordinary rational $t\in(0,1)$, using $v=1/s$ at infinity and reversing the orientation for the product. For the first pair take $m=2|Q|$ and
\[
 (t,v)=(c s^m,d s),\qquad 0<c<d<1,\qquad c,d\in\Q .
\]
The unit circle in $s$ represents $P_0^m Q_0$, where $P_0$ turns $t$ once and $Q_0$ turns $v$ once on the torus $|t|=c$, $|v|=d$. They commute by the square on this torus, and $Q_0$ surrounds $0,t$. Shrinking the circle preserves the class in $V_0$ since $0<|t|<|v|<1$. The factor $P_0^m$ disappears under both maps to $Q$ because the cosets of a cyclic subgroup partition $Q$. The arc $(1-cs^m,1-ds)$ treats the last pair of neighbours, and the image of the first arc under \eqref{eq:swap} treats $X_1X_3$. We take $c,d$ so that all three arcs at $s=1$ avoid the extra equations. This is possible since each substitution at $1$ is invertible by rational functions on its image and a nonzero polynomial cannot vanish on all rational points of an open triangle. Thus only finitely many nonzero parameter values are deleted on each arc. Applying \eqref{eq:arcpower} on small circles proves the lemma.
\end{proof}

\subsection{Summation on trace coordinates}

Choose $\F_q$ large enough to realize every point of $\Or$ with the same chosen boundary traces. A homomorphism $\rho:K\to\SL_2(\F_q)$ is specified by the images $M_i$ of the free generators. On the seven traces, precomposition by \eqref{eq:artin} interchanges the corresponding boundary traces and acts on the inner ones by
\[
 h_1(x,y,z)=(x,C-xy-z,y),\qquad
 h_2(x,y,z)=(z,y,A-yz-x).
\]
Indeed $MLM=\tr(LM)M-L^{-1}$ for determinant-one matrices, by multiplying $LM+(LM)^{-1}=\tr(LM)I$ on the left by $M$. For the first motion,
\[
 \tr(M_2^{-1}M_1M_2M_3)
 =b d-\tr((xM_2-M_1^{-1})M_3)=bd-xy+ac-z.
\]
For the second,
$\tr(M_1 M_3^{-1}M_2M_3)=cd-\tr(M_1(yM_3-M_2^{-1}))=cd-yz+ab-x$.
The second application of $h_1$ uses $C'=bc+ad=B$ and that of $h_2$ uses $A'=ac+bd=C$. Thus $h_1^2=R_yR_z$ and $h_2^2=R_zR_x$. These generate $\G^+$, since their product is $R_yR_x$ and the reversed products are inverses. Inner conjugations in $K$ preserve traces. By \eqref{eq:split} the permutations on trace tuples induced by conjugations from $G$ therefore give exactly the rotation action.

\begin{proof}[Proof of Proposition~\ref{prop:power}]
Let $I$ be the intersection of the kernels of all homomorphisms from $K$ to $\SL_2(\F_q)$. There are only finitely many, and precomposition by an automorphism permutes them. Thus $L=K/I$ is finite and every conjugation from $G$ acts on $L$. Write $G=K\rtimes B_1$ via the section in \eqref{eq:split}, with $B_1$ the lifted base group. Let $D_1$ be the image of $B_1$ on $L$. Taking the two quotients gives a surjection
\[
 \tau_0:G\longrightarrow Q=L\rtimes D_1.
\]
Indeed the product $(u,a)(v,b)=(u\,a(v),ab)$ uses the induced action on the quotient. Regard $L$ as the normal subgroup of pairs $(u,1)$.

Obtain $\tau_1$ from Lemma~\ref{lem:transport}. Since each $\tau_1(X_i)$ is conjugate to an element of $L$, $\tau_1(K)\subseteq L$. Represent each original tuple by a homomorphism $\rho:L\to\SL_2(\F_q)$. Take the new list of tuples given by
\[
                  \rho\circ\tau_1|_K .
\]
For any fixed word in $L$ choose a lift to $K$. Lemma~\ref{lem:trace} shows that its trace depends only on the original tuple, so all these operations on tuples are well defined. For $a\in Q$ put $c_a(u)=aua^{-1}$ on $L$. The operation $\rho\mapsto\rho\circ c_a$ permutes the original list of seven-tuples by surjectivity of $\tau_0$ and the preceding calculation. For any $g\in G$ and $u\in K$,
\[
 \rho(\tau_1(gug^{-1}))
   =\rho(c_{\tau_1(g)}(\tau_1(u))).
\]
Consequently the new list with multiplicities is rotation invariant.

For each of the seven words $w$ take $a_w\in Q$ with
$\tau_1(w)=a_w\tau_0(w)^J a_w^{-1}$. Triangularizing a matrix over $k$ by choosing an eigenvector shows that its power has trace equal to the sum of the powers of its eigenvalues, including at repeated roots. Thus
\[
 \tr\big(\rho(\tau_1(w))\big)
  =T_j\big(\tr((\rho\circ c_{a_w})(\tau_0(w)))\big).
\]
Here the trace inside $T_j$ occurs on the original list and $J\equiv j\bmod M$. The four boundary traces become $a_j,b_j,c_j,d_j$ throughout the list. For each inner trace its multiset is the image under $T_j$ of its original multiset. Lemma~\ref{lem:trace} places the new tuples on the cubic with parameters $A_j,B_j,C_j,D_j$. Apply the fibre sums of Section~\ref{sub:averages} with the original sign in Case 1. The denominators stay nonzero even if $B_j+sC_j=0$. In Case 2, $j$ is odd and $T_j(0)=0$, giving $A_j=B_j=C_j=0$ and $4(D_j-4)=-4d_j^2$. Substituting the three multisets gives \eqref{eq:powerone} and \eqref{eq:powertwo}.
\end{proof}

\section{A gap in the sizes of invariant sets}\label{sec:small}

\begin{thm}\label{thm:gap}
Let $p$ be odd and $S$ a non-Cayley surface over $k=\ol{\F}_p$.
Let $\Or\subset S(k)$ be a finite $\G^+$-invariant set of size $n\ge2^{33}$
with largest coordinate fibre of size $H$. Then
\begin{equation}\label{eq:gap}
 p\le 2^{14}nH(1+\log(2H)).
\end{equation}
\end{thm}

For $n<p$, Lemma~\ref{lem:largest} gives $H\le18n^{2/3}$, so
\eqref{eq:gap} yields $p\ll n^{5/3}(1+\log p)$ and $n\ge p^{3/5-o(1)}$.
If $\Or\subset\F_q^3$ with $q=p^f$ and $f$ fixed, the eigenvalues lie
in $\F_{q^2}^\times$ since the $q$th power map permutes the two roots.
Hence $H\le18\sqrt{n\tau(q^2-1)}$ and $n\ge p^{2/3-o(1)}$.
Indeed, for every $\eps>0$ we have $\tau(N)\ll_\eps N^\eps$.
For primes $\ell\ge 2^{1/\eps}$ and integers $a\ge0$ we have
$a+1\le2^a\le\ell^{a\eps}$. For each smaller prime,
$(a+1)\ell^{-a\eps}$ is bounded since the ratio of consecutive terms tends to
$\ell^{-\eps}<1$. Multiplication over the prime powers in $N$ proves the estimate.
The two lower bounds are immediate for $n\ge p$.

\subsection{Divisibility in the cyclotomic ring}

We prove Theorem~\ref{thm:gap} assuming $n<p$, as the other case of
\eqref{eq:gap} follows from $H\ge1$. Choose the boundary traces and $M$
as in Section~\ref{sub:powerstatement}. Let $\zeta_M$ be a primitive complex
$M$th root of unity. The reduction of $X^M-1=\prod_{h\mid M}\Phi_h(X)$
has distinct roots since $p\nmid M$. A root of order $M$ in $k$
cannot annul any factor with $h<M$, as $\Phi_h$ divides $X^h-1$.
Sending $\zeta_M$ to this root defines a homomorphism
$\pi:\Z[\zeta_M]\to k$ and a bijection on the groups of $M$th roots of unity.

Lift each eigenvalue by this bijection and each trace $t$ to the sum
$\widetilde t$ of its two lifted eigenvalues. In \eqref{eq:first}
or \eqref{eq:second} substitute these traces to form $\widetilde U$ and
$\widetilde L_x$. Put
\[
 \widetilde F=
 \begin{cases}
 (\widetilde a+s\widetilde b)(\widetilde d+s\widetilde c)&\text{in Case 1},\\
 -4\widetilde d^2&\text{in Case 2}.
 \end{cases}
\]
By \eqref{eq:fricke}, $\pi(\widetilde F)=F\ne0$.
For an eigenvalue $w$ of $x$, set $\rho_x=-s\widetilde w$ in Case 1
and $\rho_x=\widetilde w^2$ in Case 2. Then
\[
 \widetilde L_x=2-\rho_x-\rho_x^{-1}=(1-\rho_x)(1-\rho_x^{-1}),
 \qquad d_x=\ord(\rho_x)>1,
\]
since $L_x\ne0$. Every conjugate of $\widetilde L_x$ lies in $(0,4]$.

Let $\mathcal D$ consist of the $x\ne\pm2$ whose fibre centre belongs to $\Or$.
There are at most four such $x$ by \eqref{eq:centre}.
For $x\notin\mathcal D$ with $x\ne\pm2$ we have $m_x\mid n_x$
by \eqref{eq:rotation}, and $\rho_x^{2m_x}=1$, so $d_x\mid2n_x$.
The only possible value among $\pm2$ is $2s$ in Case 1, for which
$d_x=2$ also divides $2n_x$.

If $\rho^h=1$ and $\rho\ne1$, then
\begin{equation}\label{eq:bernoulli}
 \frac{-2h}{2-\rho-\rho^{-1}}=\sum_{i=1}^{h-1}i(h-i)\rho^i.
\end{equation}
Indeed, multiply the sum by $2-\rho-\rho^{-1}$ and reduce exponents modulo $h$.
For $1\le i<h$ the coefficient is
$2i(h-i)-(i-1)(h-i+1)-(i+1)(h-i-1)=2$.
The constant term is $-2(h-1)$, and $\sum_{i=1}^{h-1}\rho^i=-1$.
Taking $h=d_x$ and multiplying by $-2n_x/d_x$ gives
$4n_x/\widetilde L_x\in\Z[\zeta_M]$ for $x\notin\mathcal D$.
Consequently both of the following elements belong to $\Z[\zeta_M]$,
with empty product equal to $1$.
\begin{equation}\label{eq:integer}
 P=\prod_{x\in\mathcal D}\widetilde L_x,\qquad
 W=4P\left(\widetilde U-\widetilde F\sum_x\frac{n_x}{\widetilde L_x}\right).
\end{equation}

For $j\in(\Z/M)^\times$ let $\sigma_j(\zeta_M)=\zeta_M^j$ and let
$\av_j$ denote the uniform mean over these indices. We have
$\pi(\sigma_j\widetilde t)=T_j(t)$ and $\pi(\sigma_j\widetilde L_x)\ne0$,
since raising to $j$ preserves the order of $\rho_x$. Thus $\pi$ also acts on fractions with these denominators, by dividing the images.
Equations \eqref{eq:powerone} and \eqref{eq:powertwo} now give
$\pi(\sigma_jW)=0$ for every $j$.
Represent $W$ by a polynomial in $\zeta_M$ of degree less than $\varphi(M)$
with integer coefficients, using division by the monic $\Phi_M$.
Modulo $p$ this polynomial vanishes at the $\varphi(M)$ distinct
$\pi(\zeta_M)^j$, so all its coefficients are divisible by $p$.

For $u\in\Z[\zeta_M]$, multiplication by $u$ has an integral matrix
in the basis $1,\ldots,\zeta_M^{\varphi(M)-1}$ of consecutive powers starting
at degree zero. Evaluation at the $\varphi(M)$ distinct roots of $\Phi_M$
diagonalizes the matrix over $\C$, since a polynomial of smaller degree
vanishing at every root is zero. The determinant is $\prod_j\sigma_j u$,
a nonzero integer whenever $u\ne0$.
For positive numbers with weights summing to one, the arithmetic mean
dominates the geometric mean by applying $\log t\le t-1$ to each number
divided by the arithmetic mean and averaging.
Applying this to $|\sigma_j(W/p)|$ gives
\begin{equation}\label{eq:norm}
 p\le\av_j|\sigma_j W|\qquad\text{if }W\ne0.
\end{equation}

\subsection{Averaging the denominators}

For $h=d_x$ the powers $\rho_x^j$ run uniformly over the primitive
$h$th roots since the units modulo $M$ map onto the units modulo $h$.
Summing \eqref{eq:bernoulli} over all nonidentity $h$th roots replaces
each $\rho^i$ on the right by $-1$, by the geometric series formula. Thus
\[
 \sum_{\rho^h=1,\ \rho\ne1}\frac1{2-\rho-\rho^{-1}}
 =\frac1{2h}\sum_{i=1}^{h-1}i(h-i)=\frac{h^2-1}{12},
\]
where the last sum follows by telescoping squares and cubes.
Counting integers prime to $h$ by inclusion and exclusion gives
$\varphi(h)=h\prod_{\ell\mid h,\ \ell\ {\rm prime}}(1-1/\ell)$. Hence
\begin{equation}\label{eq:phi}
 \frac h{\varphi(h)}
 =\prod_{\ell\mid h,\ \ell\ {\rm prime}}\frac{1+\ell^{-1}}{1-\ell^{-2}}
 \le\left(\sum_{a\mid h}\frac1a\right)\left(\sum_{m\ge1}\frac1{m^2}\right)
 \le2(1+\log h).
\end{equation}
Indeed, expansion of the numerator product gives the squarefree divisors,
and expansion of the reciprocal factors gives a subsum of the second series.
Integrating $1/t$ and $1/t^2$ from $1$ bounds the two sums.
For $x\notin\mathcal D$ we have $h\le2H$, whence
\[
 \av_j\frac1{\sigma_j\widetilde L_x}
 \le\frac{h^2-1}{12\varphi(h)}
 \le \frac H3(1+\log(2H)).
\]
At each embedding, $|P|\le4^4$ and $|P/\widetilde L_x|\le4^3$
for $x\in\mathcal D$. All lifted traces are real of absolute value at most $2$,
so $|\widetilde U|\le4n$ and $|\widetilde F|\le16$ in both cases.
Summing separately over $\mathcal D$ and its complement in \eqref{eq:integer} gives
\begin{equation}\label{eq:budget}
 \av_j|\sigma_j W|
 \le4^5 n\left(4+16\left(\frac14+\frac H3(1+\log(2H))\right)\right)
 \le2^{14}nH(1+\log(2H)).
\end{equation}
The last inequality uses $H(1+\log(2H))\ge1$.

\subsection{An upper bound for the mean square}

Take the two lifted eigenvalues of $y$ and the two of $z$ at each point,
with multiplicities. In Case 1 multiply the two entries for $z$ by $s$.
Let $\nu(\alpha)$ be the proportion of these $4n$ entries equal to $\alpha$.
For each coordinate an entry determines the trace, and it occurs at most twice
at any one point in that coordinate. Therefore
$\nu(\alpha)\le H/n<1/960$ by Lemma~\ref{lem:largest}.
Set $r=1$ in Case 1 and $r=2$ in Case 2.
As $j$ is odd and $(w+w^{-1})^2-2=w^2+w^{-2}$, we have
\[
 \frac{\sigma_j\widetilde U}{4n}=\sum_\alpha\nu(\alpha)\alpha^{rj}.
\]
The sum of the primitive $h$th roots is $\mu(h)$.
Indeed, summing these sums over all divisors of $h$ gives $1$ for $h=1$
and $0$ otherwise. This recursion determines each sum, and the same
recursion holds for $\mu$ by expanding $\prod_{\ell\mid h,\ \ell\ {\rm prime}}(1-1)$.
For $h_{\alpha,\beta}=\ord((\alpha/\beta)^r)$ we obtain
\begin{equation}\label{eq:msq}
 \av_j\left|\frac{\sigma_j\widetilde U}{4n}\right|^2
 =\sum_{\alpha,\beta}\nu(\alpha)\nu(\beta)
       \frac{\mu(h_{\alpha,\beta})}{\varphi(h_{\alpha,\beta})}.
\end{equation}

Only the integers $h$ with $\mu(h)=1$ and $\varphi(h)<32$ can contribute
a ratio greater than $1/32$. Four distinct prime factors would give
$\varphi(h)\ge 1\cdot2\cdot4\cdot6=48$. Thus $h=1$ or $h$ is a product
of primes $\ell<q$ with $(\ell-1)(q-1)<32$. The smaller prime is at most
$5$, since $6\cdot10>32$. For $\ell=2,3,5$ the upper bounds on $q$ are
respectively $32,16,8$. This gives the set
\[
 \mathcal H=\{1,6,10,14,15,21,22,26,33,34,35,38,39,46,58,62\}.
\]
In this order the totients are
$1,2,4,6,8,12,10,12,20,16,24,18,24,22,28,30$, with sum $237$.
For fixed $\alpha,h$, there are at most $r\varphi(h)$ choices of $\beta$,
since each primitive $h$th root specifies $\beta^r$.
Bounding the excess over $1/32$ for each fixed $\alpha$ in \eqref{eq:msq} gives
\begin{equation}\label{eq:upper}
 \av_j\left|\frac{\sigma_j\widetilde U}{4n}\right|^2
 \le \frac1{32}+\frac{rH}n\sum_{h\in\mathcal H}\left(1-\frac{\varphi(h)}{32}\right)
 <\frac{960+275r}{30720}.
\end{equation}

\subsection{A lower bound in the case of equality}

Suppose $W=0$. Since $P\ne0$, \eqref{eq:integer} gives
\begin{equation}\label{eq:lower}
 \left|\frac{\sigma_j\widetilde U}{4n}\right|
 =\frac{|\sigma_j\widetilde F|}4
    \sum_x\frac{n_x}{n}\frac1{\sigma_j\widetilde L_x}.
\end{equation}
In Case 2 the geometric mean of $|\sigma_j\widetilde F|$ is at least $4$,
by $\widetilde F=-4\widetilde d^2$ and the nonzero integral determinant
for $\widetilde d$. Each reciprocal in \eqref{eq:lower} is at least $1/4$.
The mean square is therefore at least $1/16$, exceeding $1510/30720$.

In Case 1 the geometric mean of $|\sigma_j\widetilde F|$ is at least $1$
by the same determinant argument, as $\pi(\widetilde F)\ne0$.
For $h=d_x$, the geometric mean of $\sigma_j\widetilde L_x$ is
$\Phi_h(1)^{2/\varphi(h)}$ by the factorization of $\widetilde L_x$
and the uniform distribution of $\rho_x^j$.
Applying the arithmetic-geometric mean inequality first with weights
$n_x/n$ in \eqref{eq:lower} and then to the squares over $j$, we obtain
\[
 \av_j\left|\frac{\sigma_j\widetilde U}{4n}\right|^2
 \ge \frac{2^{-2R}}{16},\qquad
 R=\sum_x\frac{n_x}{n}\frac{2\log_2\Phi_{d_x}(1)}{\varphi(d_x)}.
\]
For $h>1$, evaluating $(X^h-1)/(X-1)$ at $1$ gives
$\prod_{a\mid h,\ a>1}\Phi_a(1)=h$.
Induction gives $\Phi_h(1)=\ell$ if $h=\ell^a$ is a prime power,
and $1$ otherwise, since multiplying one factor $\ell$ for each prime
power dividing $h$ already gives $h$.

For $h=\ell^a\ge64$,
\[
 \frac{2\log_2\ell}{\varphi(h)}
 \le\frac{2\log_2 h}{h-1}\le\frac{12}{63}.
\]
The first inequality follows from
$(h-1)/(\ell-1)=1+\ell+\cdots+\ell^{a-1}\le a\ell^{a-1}$.
The second follows by differentiation, since $\log h>1-1/h$ for $h>1$.
Hence the contribution of all $d_x\ge64$ to $R$ is at most $12/63$.

For $h>2$ the primitive roots of order $h$ pair under inversion,
and each pair $\rho_x,\rho_x^{-1}$ determines $x$ in Case 1.
There are at most $\varphi(h)/2$ such $x$ and at most one when $h=2$.
Since $n_x\le H$, the contribution of $d_x<64$ to $R$ is bounded by
\[
 \frac Hn\left(1+\sum_{h=2}^{63}\log_2\Phi_h(1)\right)
 =\frac Hn\log_2\big(2\operatorname{lcm}(1,\ldots,63)\big)<\frac{100}{960}.
\]
Indeed, the maximal powers of $2,3,5,7$ up to $63$ are $32,27,25,49$.
Discarding multiples of $2,3,5,7$ among integers from $8$ to $63$ leaves the primes
\[
 11,13,17,19,23,29,31\qquad\text{and}\qquad37,41,43,47,53,59,61 .
\]
The logarithm is less than
$1+5+5+5+6+7\cdot5+7\cdot6=99$.
Thus $R<12/63+100/960<3/10$.
Since $8\cdot13^5=2970344<3200000=20^5$, the mean square exceeds
$2^{-3/5}/16>13/320=1248/30720$, contradicting \eqref{eq:upper} for $r=1$.

Both cases give $W\ne0$. Equations \eqref{eq:norm} and \eqref{eq:budget}
now prove Theorem~\ref{thm:gap}.

\section{Square classes over the prime field}\label{sec:classes}

We return to $S_e$ in \eqref{eq:twist}. To prove Theorem~\ref{thm:uniform} we will partition the nonfixed points into invariant classes and show that one orbit occupies more than half of each class. We begin by counting the points of each class on a regular fibre. Throughout this section and the next two we exclude the Cayley cubic.

\subsection{Frobenius on a rotation cycle}\label{sub:rational}

Let $x\in L_{e_x}$ and $x=w+w^{-1}\ne\pm2$. For one sign $\sigma_x$ we have
\begin{equation}\label{eq:sign}
 w^p=e_x w^{\sigma_x},\qquad
 m_x=\ord(w^2)\mid N_x:=p-\sigma_x,\qquad \ord(w)\mid p^2-1.
\end{equation}
Indeed $w^p$ is a root of $W^2-e_x x W+1$. Replacing $w$ by $w^{-1}$ leaves $\sigma_x$ unchanged. The eigenvalues at $x=\pm2$ also have order dividing $p^2-1$. Thus Lemma~\ref{lem:largest} gives
\begin{equation}\label{eq:largestprime}
 H\le18\sqrt{nT},\qquad T=\tau(p^2-1),
\end{equation}
for every nonempty rotation-invariant subset of $S_e$.

Suppose $x$ is regular. Write $\sigma=\sigma_x$. In \eqref{eq:uv} we have
\[
 Y^p=e_yY,\qquad Z^p=e_z Z,\qquad \kappa_x^p=\kappa_x.
\]
The conditions $y^p=e_yy$ and $z^p=e_zz$ are equivalent to
\begin{equation}\label{eq:frobenius}
 (u^p,v^p)=
 \begin{cases}
 e_y(u,v)&\text{if }\sigma=1,\\
 e_y(v,u)&\text{if }\sigma=-1 .
 \end{cases}
\end{equation}
Indeed, raising the two linear expressions in \eqref{eq:uv} to the $p$th power either preserves or exchanges the two coefficients in $z-Z$, up to the factor $e_x$. The equivalence follows from $e_xe_y=e_z$ and the invertibility of the change of coordinates.

Thus $u^{p-1}=e_y$ or $u^{p+1}=e_y\kappa_x$, respectively. The fibre has $N_x$ points, and if $u_0$ is any solution, the set of parameters is $u_0\mu_{N_x}$. Since there are at most six nonregular values per axis, each with at most $2p$ points, we obtain
\begin{equation}\label{eq:countall}
 |S_e|=p^2+O(p).
\end{equation}
To parametrize the cycle through $u_0$, put $E_x=N_x/m_x$. Since $\langle w^2\rangle$ is the unique subgroup of order $m_x$ of $\mu_{N_x}$, the parameter $u=u_0t^{E_x}$, with $t\in\mu_{N_x}$, gives every point on the cycle exactly $E_x$ times. Its projection to $y$ is
\begin{equation}\label{eq:source}
 y=Y+\alpha t^{E_x}+\beta t^{-E_x},\qquad
 \alpha=u_0,\quad \beta=\kappa_x/u_0 .
\end{equation}
For the full fibre, $t\mapsto(u,v)=(u_0t,\kappa_x/(u_0t))$ followed by \eqref{eq:uv} gives each point exactly once. Its projection to $y$ can have multiplicity two.

\subsection{Double lines and square classes}\label{sub:square}

Write $\chi$ for the quadratic character on $\F_p$, taking the values $1$ on nonzero squares, $-1$ on nonsquares and $0$ at zero. For a generator $g$ of $\F_p^\times$ we have $g^{(p-1)/2}=-1$, whence $\chi(u)=u^{(p-1)/2}$ for $u\ne0$. First suppose all three signs are positive.

Double lines at both $x=2$ and $x=-2$ would imply the Cayley parameters by \eqref{eq:bad}. If a double line occurs, we may place it at $z=2$ by permuting the coordinates and, if necessary, negating two of them along with their coefficients. Negating coordinates preserves their Frobenius signs. We then have
\[
 A=B,\qquad D=4-2C-A^2/4.
\]
If $C\ne\pm A$, this is the only double line. Otherwise, after changing the signs of both $x$ and $y$ if needed, we have
\begin{equation}\label{eq:triple}
 A=B=C=a\ne0,\qquad D=4-2a-a^2/4 .
\end{equation}
The three sections at $x=2$, $y=2$ and $z=2$ are then double lines.

For a double line at $z=2$ put $z'=C-xy-z$. On the surface,
\begin{equation}\label{eq:class}
 (z-2)(z'-2)=(x+y-A/2)^2 .
\end{equation}
Away from the common fixed points of all three involutions, define $\epsilon_z=\chi(z-2)$ if $z\ne2$, and $\epsilon_z=\chi(z'-2)$ if $z=2$. The second prescription is well defined because $R_x,R_y$ fix every point with $z=2$, so $z'=2$ there would give a common fixed point. By \eqref{eq:class}, $\epsilon_z$ is invariant under all three moves. There are $O(1)$ common fixed points, since for $x\ne\pm2$ they must be centres, and at $x=2s$ they must satisfy both $2y+xz=B$ and $yz=A-2x$.

Under \eqref{eq:triple} we obtain three invariant signs. In the coordinates $X=x-2,Y'=y-2,Z'=z-2$ the equation reads
\[
 (X+Y'+Z'+4-a/2)^2+XY'Z'=0 .
\]
If two of $X,Y',Z'$ vanish, the point is fixed by all three moves, since it lies on two double lines and each is fixed pointwise by the two involutions preserving its coordinate. If exactly one vanishes at a nonfixed point, the corresponding involution changes that coordinate and leaves the other two unchanged. At the resulting point none vanishes. Thus
\begin{equation}\label{eq:product}
 \epsilon_x\epsilon_y\epsilon_z=\chi(-1)
\end{equation}
throughout the complement of the fixed points.

We call the sets of nonfixed points with prescribed invariant signs \emph{classes}. With one double line we prescribe $\epsilon_z$ and with three we prescribe the triple subject to \eqref{eq:product}. When all $e_i$ are positive and there is no double line, or when two $e_i$ are negative, we take a single class of all nonfixed points.

When two $e_i$ are negative, a double line can occur only in the positive direction. For instance, if $e_x=-1$ then $e_y=-e_z$, so $B=sC$ would imply $B=C=0$. The equality $D+2sA=4$ would then imply $A=0,D=4$. If the double line is at $z=2$ and $e_x=e_y=-1$, then $u=x+y-A/2\in L_{-1}$. For $u\ne0$ we have $\chi(u^2)=u^{p-1}=-1$. Thus \eqref{eq:class} gives $\chi(z'-2)=-\chi(z-2)$ whenever $u\ne0$ on this twist.

\subsection{Halves of a fibre}

Suppose all $e_i$ are positive and the section at $z=2$ is a double line. For regular $x$, the projection to $z$ on the full fibre is $z=Z-wu_0t-w^{-1}\kappa_x/(u_0t)$ by \eqref{eq:uv}. One branch value is $2$, since the equation at $z=2$ has a double root in $y$. Frobenius fixes the unique point above $2$, so that point is rational. Using its parameter as $u_0$, we obtain
\begin{equation}\label{eq:half}
 z-2=\gamma(t+t^{-1}-2)=\gamma(t-1)^2/t,\qquad
 t\in\mu_{N_x},\qquad \gamma=(2-Z)/2\in\F_p^\times .
\end{equation}
Indeed, the two Laurent coefficients are equal because $t=1$ is a critical point. For $t\ne1$ one has
\begin{equation}\label{eq:torussign}
 \chi\big((t-1)^2/t\big)=\sigma t^{N_x/2}.
\end{equation}
For $\sigma=1$ this follows by taking the $(p-1)/2$ power. For $\sigma=-1$ we use $(t-1)^{p-1}=-1/t$. Since $e_x=1$, \eqref{eq:sign} gives $w\in\mu_{N_x}$, so the rotation multiplies $t$ by a square in this group. Since $w^2\ne1$, invariance gives $\epsilon_z=\chi(\gamma)\sigma t^{N_x/2}$ also at $t=1$. The two signs therefore divide the fibre into equal halves.

In the case of three double lines, the sign $\epsilon_x$ is fixed on the fibre and the other two determine each other by \eqref{eq:product}. There are $p/2+O(1)$ regular $x$ of each sign. For one double line the two halves occur for every regular $x$. In conjunction with \eqref{eq:countall}, this proves that each of the $b$ classes has size
\begin{equation}\label{eq:classcount}
 p^2/b+O(p),\qquad
 b=\begin{cases}
  1&\text{if two $e_i$ are negative or there is no double line},\\
  2&\text{if all $e_i$ are positive and there is one double line},\\
  4&\text{if all $e_i$ are positive and there are three double lines}.
 \end{cases}
\end{equation}

\subsection{The projection of a class}\label{sub:projection}

Fix a class $\mathcal C$. If there is one double line, we place it at $z=2$. If there are three, we use \eqref{eq:triple}. When two Frobenius signs are negative, we choose the first coordinate so that $e_x=-1$. Write $\mathcal C_x$ for the section of $\mathcal C$ at $x$. The set $\mathcal X$ in the table below satisfies $\operatorname{pr}_x(\mathcal C)\subseteq\mathcal X$. By the counts in this section,
\begin{equation}\label{eq:allowed}
 \begin{aligned}
  |\mathcal C_x|&=N_x/\ell\qquad(x\in\mathcal X\text{ regular}),\\
  |\mathcal X|&=p/q+O(1),\qquad q=b/\ell,\\
  \#\{\text{double lines at }x=2\text{ or }-2\}&=q-1.
 \end{aligned}
\end{equation}
The values of $\ell$ and $q$ are as follows.
\[
\begin{array}{lccc}
 \text{Frobenius signs and double lines}&\mathcal X&\ell&q\\ \hline
 \text{Two negative signs}& L_{-1}&1&1\\
 \text{All positive, no double line}&\F_p&1&1\\
 \text{All positive, one double line}&\F_p&2&1\\
 \text{All positive, three double lines}
 &\{2\}\cup\{x\ne2:\chi(x-2)=\epsilon_x\}&2&2
\end{array}
\]
In the last row $x$ ranges over $\F_p$. The factor $q$ will also occur in the count of pairs.

\section{Variance of the coordinate counts}\label{sec:large}

Fix a class $\mathcal C$ and the projection of Section~\ref{sub:projection}. We count pairs of points of an invariant subset with the same first coordinate. This will show that a subset occupying at most half the class can meet only a small fraction of the fibres.

\begin{prop}\label{prop:variance}
Let $\mathcal U\subseteq\mathcal C$ be $\G$-invariant and let $n=|\mathcal U|$. If $n\le|\mathcal C|/2$, then
\begin{equation}\label{eq:halfbound}
 n\ll pT^9,\qquad T=\tau(p^2-1),
\end{equation}
with an absolute implied constant.
\end{prop}

We may assume $n>0$ and take $p$ sufficiently large. Write $n_x$ for the number of points of $\mathcal U$ above $x\in\mathcal X$, taking $n_x=0$ when the fibre is empty. Define $n_z$ likewise on $L_{e_z}$. In this section $H$ denotes the size of the largest fibre of $\mathcal U$ in any direction.

\subsection{Counting rotation cycles}

Let $s$ be the number of $x$ with $n_x>0$ and let $J$ be the number of rotation cycles of $\mathcal U$ on regular $z$-fibres. For each regular coordinate value occurring in $\mathcal U$, the order $d$ of its eigenvalues divides $p^2-1$ and satisfies $d\le2m\le2H$, where $m$ is the period on that fibre. For a given order $d$ there are at most $d$ possible coordinate values. It follows that
\begin{equation}\label{eq:cycles}
 s\le6+2HT,\qquad
 J=\sum_{z\ {\rm regular}}\frac{n_z}{m_z}
 \le\sum_{d\mid p^2-1}d\,\frac{2H}{d}=2HT .
\end{equation}
In particular $J^2\ll nT^3$ by \eqref{eq:largestprime}.

\subsection{Two cycles with a common projection}

For the $i$th cycle on a regular fibre $z=z_i$, let $a_i(x)$ count its points with first coordinate $x$. Put $N_i=N_{z_i}$ and $E_i=N_i/m_{z_i}$. Fix $\rho\in L_{e_x}\setminus\{0\}$ and use the coordinate $X=x/\rho$. After a cyclic permutation of the variables, the projection in \eqref{eq:source} becomes
\begin{equation}\label{eq:proj}
 X=(c_i+\alpha_i t^{E_i}+\beta_i t^{-E_i})/\rho,\qquad
 t\in\mu_{N_i},\qquad \alpha_i\beta_i\ne0 .
\end{equation}
Here $c_i/\rho\in\F_p$. By \eqref{eq:frobenius}, after division by $\rho$ Frobenius fixes both Laurent coefficients when $\sigma_{z_i}=1$ and exchanges them when $\sigma_{z_i}=-1$. The allowed parameters satisfy $t^p=t^{\sigma_{z_i}}$ and each finite $X$ with $x=\rho X$ has $E_i a_i(x)$ such parameters.

Over $k$ the map in \eqref{eq:proj} is Galois of degree $2E_i$. The substitutions $t\mapsto\zeta t$ for $\zeta^{E_i}=1$ and $t\mapsto\eta/t$ for $\eta^{E_i}=\beta_i/\alpha_i$ give $2E_i$ distinct automorphisms. The equation in $t$ has degree $2E_i$ after clearing denominators, so the $2E_i$ automorphisms give the full degree. A finite branch value is a value where two roots merge. Solving first for $t^{E_i}$ gives two such values $(c_i\pm2\sqrt{\alpha_i\beta_i})/\rho$, each with multiplicity two at every preimage, since $p\nmid E_i$. In terms of $x$ they are the roots of the discriminant in $y$,
\begin{equation}\label{eq:delta}
 \Delta(x,z_i)=(xz_i-B)^2-4(x^2+z_i^2-Ax-Cz_i-D).
\end{equation}
Indeed, the power map is unramified on the multiplicative group, and a double root in $y$ means there is a single point of the conic above $x$.

As a polynomial in $Z$, $\Delta(x,Z)$ has coefficients $x^2-4$, $4C-2Bx$ and $B^2-4x^2+4Ax+4D$ in descending order. Their simultaneous vanishing is precisely \eqref{eq:bad} at $x=\pm2$. By \eqref{eq:allowed} there are $q-1$ such values. For a given regular $z_i$, at most four values $z_j$ can share any other finite branch value, since there are at most two roots of $\Delta(x,Z)$ for each such $x$.

Suppose the two cycles share no further finite branch value. We prove
\begin{equation}\label{eq:collision}
 \sum_{x\in\mathcal X}a_i(x)a_j(x)
 \le \frac{qp}{E_iE_j}+O(\sqrt p).
\end{equation}
If $\max(E_i,E_j)\ge\sqrt p/20$, the sum is at most
$2\min(N_i/E_i,N_j/E_j)=O(\sqrt p)$, since each projection has multiplicity at most two on a cycle.
Henceforth both indices are smaller than $\sqrt p/20$.

Write $X=F_i(t)=F_j(u)$ for the two expressions in \eqref{eq:proj}, now with $X$ indeterminate.
In a common algebraic closure of $k(X)$ take a root $t$ of the first equation and a root $u$ of the second.
Then $K=k(X,t,u)$ contains all the roots by the substitutions above. Write
$d=[K:k(X)]\le 4E_iE_j<p/100$ and let $G$ be the group of automorphisms of $K$ fixing $k(X)$.
It has order $d$ and projects onto both groups of substitutions, denoted by $D_i,D_j$.
Indeed, at each adjunction an embedding extends by sending the new generator to any root of its transformed minimal polynomial. These roots are distinct by separability, so the number of choices multiplies by the degree at each step. All images lie in the splitting field, and an embedding into this field is onto by dimension. Each pair of roots generates $K$, so each $G$-orbit of pairs has size $d$.

\subsection{Local expansions and the number of orbits of pairs}\label{sub:localcount}

We describe the orders of rational functions in $K$. The same construction will also apply to
$K=k(X,Y)$ with $Y^2=P(X)$ for a squarefree polynomial $P\in\F_p[X]$ of degree between one and five. In this case $d=2$ because a simple zero of $P$ has odd order, and $G$ consists of the identity and $Y\mapsto-Y$.

At a finite value $c$ put $X=c+v^e$, taking $e=2$ at a branch value of either map and $e=1$ elsewhere. In the quadratic case the finite branch values are the zeros of $P$. At infinity put $X=v^{-e}$, taking $e=\operatorname{lcm}(E_i,E_j)$ for the two maps, and $e=2$ or $1$ according as $\deg P$ is odd or even. In all cases $p\nmid e$.

All the roots have Laurent expansions in $k((v))$. Indeed a unit power series has an $m$th root for $p\nmid m$ once we choose a root $a$ of its constant term. The coefficient of the next unknown in each equation is $ma^{m-1}\ne0$. For $t^{E_i}$ the quadratic has constant term $\beta_i/\alpha_i$ and discriminant
\[
 ((\rho X-c_i)^2-4\alpha_i\beta_i)/\alpha_i^2.
\]
At a finite branch value of $F_i$ this discriminant has order two in $v$.
Both roots are units at every finite value. At infinity one root has order $-e$ and the other has order $e$, by their sum and product.
Thus $t$ has order $\pm e/E_i$ at infinity. The same calculation gives $\pm e/E_j$ for $u$. For $Y$ one factors the leading power of $v$ from $P(X)$ and takes the square root of the unit.

Group the $d$ embeddings into $k((v))$ over the indicated substitution by $v\mapsto\xi v$, $\xi^e=1$.
Call each group of embeddings a place above the given value. Each group has size $e$.
At a finite branch value the change $v\mapsto-v$ interchanges the roots of at least one quadratic, and the same holds at infinity for $Y$ of odd defining degree.
At infinity for the two maps, a substitution fixing the expansions must satisfy
$\xi^{e/E_i}=\xi^{e/E_j}=1$, hence $\xi=1$.
Consequently the sum of the indices $e$ above any value is $d$.

For a nonzero $h\in K$ let $\ord_P h$ be the least exponent in its expansion at a place $P$, independent of the choice of embedding in that group.
Only finitely many orders are nonzero, since $h$ and $h^{-1}$ are polynomials in the generators with rational function coefficients, and the generators are regular at finite values.
The product $\prod_{\gamma\in G}\gamma(h)$ belongs to $k(X)$.
Indeed it is fixed by $G$, and any element whose minimal polynomial over $k(X)$ has degree greater than one has a distinct conjugate obtained by extending an embedding of its simple subfield.
At each base value the order of the product in $v$ equals $e$ times the sum of the orders of $h$ over that value.
Factoring a rational function into linear factors and counting its order at infinity therefore gives
\begin{equation}\label{eq:ordersum}
 \sum_P\ord_P h=0.
\end{equation}
In particular, functions with poles bounded by prescribed orders of total sum $L$ form a $k$-space of dimension at most $L+1$. At a place outside the prescribed poles the first $L+1$ coefficients determine the function, since a nonzero difference would have more zeros than poles, counted with multiplicity.

For the two maps put $H_i=\{\gamma\in D_i:(\gamma,1)\in G\}$, which is normal in $D_i$ by surjectivity of the first projection.
Since the second projection is onto, $d=2E_j|H_i|$, so the number of orbits of pairs is $[D_i:H_i]$.
Each reflection $t\mapsto\eta/t$ fixes a point $t_0$ with $t_0^2=\eta$. Here
$t_0^{2E_i}=\beta_i/\alpha_i$, so $c=F_i(t_0)$ is a branch value.
If $F_j$ is unramified at $c$, choose an expansion with $t(0)=t_0$ by extending the corresponding embedding of $k(t)$ to $K$. Under $v\mapsto-v$ the two values of $t^{E_i}$ interchange, and $t$ goes to $\eta/t$ by the uniqueness of the root with constant term $t_0$ on the other sheet. The expansion of $u$ lies in $k[[v^2]]$. This change of parameter preserves the image of $K$, since it takes the generators to roots of the same equations, all in that image. It induces $(t\mapsto\eta/t,1)\in G$, proving that the reflection belongs to $H_i$.
With no common finite branch value this accounts for all reflections, whose products give all rotations. With one common value there is still a reflection in $H_i$, since the other branch value has a preimage $t_0$ as above. The quotient by $H_i$ is thus generated by the image of a rotation generator, since each reflection is a rotation times the one in $H_i$. This image equals its inverse, as conjugation by the reflection inverts it. Thus in both cases
\[
 4E_iE_j/d=[D_i:H_i]\le q .
\]

\subsection{An auxiliary function for rational parameters}

A finite value outside the branch values will be called ordinary.
Fix a representative $(t,u)$ of one orbit of pairs. Above each ordinary $c$, the $d$ expansions of this pair give $d$ distinct pairs of constant terms, since a simple root has a unique expansion with that constant term.
Taking all the representatives gives all $4E_iE_j$ pairs exactly once. Indeed, after choosing one embedding of the splitting field, the other embeddings are its composites with $G$, and distinct roots of each equation specialize to distinct roots at $c$.

We count ordinary places above $c\in\F_p$ where the constant terms satisfy
\[
 t(0)^p=t(0)^{\sigma_{z_i}},\qquad
 u(0)^p=u(0)^{\sigma_{z_j}} .
\]
These are exactly the parameters in $\mu_{N_i}\times\mu_{N_j}$. In the quadratic case we count ordinary places with $c,Y(0)\in\F_p$. If there is such a place, raising the coefficients of the expansions there to the $p$th power and fixing $v=X-c$ induces an automorphism $\phi$ of $K$ acting by
\[
 a\longmapsto a^p\quad(a\in k),\qquad X\longmapsto X,\qquad
 (t,u)\longmapsto(t^{\sigma_{z_i}},u^{\sigma_{z_j}})
\]
or by $Y\mapsto Y$ in the quadratic case.
In fact, coefficient Frobenius on $F_i$ preserves its two Laurent coefficients or interchanges them according to $\sigma_{z_i}$. The prescribed power of $t$ thus satisfies the transformed equation with the required constant term, which determines its expansion. The same argument applies to $u$ and to $Y$. The images generate $K$ and the formulas are the same at every counted place. Thus $\phi(g)$ and $g^p$ have equal values there whenever $g$ is regular there. If there is no such place the upper bound is immediate.

Let $D_\infty$ denote the list of orders $e$ at the places above infinity, with zero entries elsewhere.
A $k(X)$-basis with poles bounded by $4D_\infty$ can be selected from
$t^a u^b$ with $0\le a<2E_i$, $0\le b<2E_j$. Reducing by the two polynomial equations gives their span as a finite-dimensional algebra without zero divisors over $k(X)$. Multiplication by any nonzero element is injective and hence surjective, so this algebra is a field and equals $K$. The pole bound follows from the orders at infinity. For the quadratic equation take $1,Y$, since the pole order of $Y$ is $e\deg P/2$.
The same bounds hold for the images under $\phi$.
For $L\ge4d$, multiplying the chosen basis by
$X^s$, $0\le s\le\lfloor L/d\rfloor-4$, gives at least $L-4d$ functions independent over $k$, with poles bounded by $\lfloor L/d\rfloor D_\infty$, a list of total sum at most $L$.

Take
\[
 A_0=\lfloor p/2\rfloor,\qquad R=\lfloor\sqrt p/10\rfloor,\qquad B_0=R+10d
\]
and denote the two resulting families for $L=A_0,B_0$ by $f_a,g_b$, respectively.
The $f_a$ are independent over $K^p=\{h^p:h\in K\}$.
Indeed, elimination on their series at any ordinary place gives a new basis of their $k$-span with distinct orders between $0$ and $A_0$ by \eqref{eq:ordersum}. To obtain it, choose a series of least order and cancel its leading term in the others, then repeat on the remaining span. Multiplication by nonzero $p$th powers keeps the orders distinct modulo $p$, so the term of least order cannot cancel. The change of basis is over $k\subseteq K^p$.

Let $\partial=d/dX$ on $K$, obtained by differentiating the equations of the generators. Their separable minimal polynomials determine the derivatives uniquely, as the coefficient of each unknown derivative is the nonzero polynomial derivative evaluated at the generator. This rule respects polynomial relations by division by the minimal polynomial at each adjunction. Equivalently, on expansions we use $(dX/dv)^{-1}d/dv$.
At infinity this operator does not increase pole orders. At a finite branch value each application can decrease the order by at most $e$, and at an ordinary place it preserves regularity.
Impose the linear identities over $k$ in the unknowns $c_{ab}\in k$
\[
 \sum_{a,b}c_{ab}(\partial^r f_a)\phi(g_b)=0
 \qquad(0\le r<R).
\]
For fixed $r$ the poles have common bounds of total sum at most $A_0+B_0+5rd$, since there are at most five finite branch values.
By the dimension bound following \eqref{eq:ordersum}, a nonzero solution exists. Indeed, the excess of unknowns over conditions is at least
\begin{align*}
 &(A_0-4d)(B_0-4d)-R(A_0+B_0+1+10dR)\\
 &\qquad =6A_0d-24d^2-14dR-(1+10d)R^2-R>0 ,
\end{align*}
since $24d^2\le0.24pd$, $(1+10d)R^2\le0.11pd$ and $14dR+R=O(d\sqrt p)$.

The function $H_0=\sum_{a,b}c_{ab}f_ag_b^p$ is nonzero by the independence over $K^p$ and the independence of the $g_b$ over $k$.
It has total pole order at most $A_0+pB_0$. At every counted place the first $R$ derivatives, starting with order zero, vanish because $\partial$ kills $p$th powers and $\phi(g_b)$ has the value of $g_b^p$.
As $R<p$ and $v=X-c$, the coefficients of degrees $0,\ldots,R-1$ vanish by division by the corresponding factorials. By \eqref{eq:ordersum} the count is at most
\[
 \frac{A_0+pB_0}{R}=p+O(d\sqrt p).
\]
Summing over the at most $q$ orbits gives at most $qp+O(E_iE_j\sqrt p)$ ordinary parameter pairs, since the number of orbits times $d$ is $4E_iE_j$. The at most four finite branch values contribute at most $16E_iE_j$ pairs. Division by $E_iE_j$ proves \eqref{eq:collision}.

For later use, if $P\in\F_p[X]$ has degree at most five and is not a square over $k$, then
\begin{equation}\label{eq:charbound}
 \left|\sum_{c\in\F_p}\chi(P(c))\right|\ll\sqrt p,\qquad \chi(0)=0 .
\end{equation}
Indeed, remove square factors over $\F_p$, changing the sum at at most five values. The remaining polynomial is the product of a constant and the distinct monic irreducible factors that had odd multiplicity. These factors have simple roots, since their degrees are below $p$ and each is coprime to its derivative. At least one occurs by the nonsquare hypothesis. For this polynomial the equation $Y^2=P(X)$ has $p+\sum_c\chi(P(c))$ affine points. The preceding upper bound with $d=2$ applies to all but at most five points. Multiplying $P$ by a nonsquare in $\F_p^\times$ reverses the sign of the sum, giving the other inequality.

\subsection{Summing over the cycles}

To bound the contribution of the omitted pairs, we group the cycles by their common $z$. Let $A_z(x)$ count the points of $\mathcal U$ with coordinates $x,z$. Since $A_z(x)\le2$, each ordered pair $z,z'$ contributes at most $2n_z$. With at most four exceptional partners for each regular value, the regular pairs sharing an additional branch value contribute at most $8n$. For each of the at most six nonregular $z$, the sum over all $z'$ is at most $2n$ since $A_z(x)\le2$ and $\sum_{z'} A_{z'}(x)=n_x$. Counting both orders gives a bound of $24n$.

The sum of $1/E_i=m_{z_i}/N_i$ over the cycles is at most $n/(p-1)$. Hence \eqref{eq:cycles} and \eqref{eq:collision} give
\[
 \sum_{x\in\mathcal X}n_x^2
 \le \frac{qpn^2}{(p-1)^2}+O(n+J^2\sqrt p)
 \le \frac{qn^2}{p}+O(n\sqrt p\,T^3).
\]
We used $n\le2p^2$. Since $|\mathcal X|=p/q+O(1)$, expanding the square gives
\begin{equation}\label{eq:variance}
 \sum_{x\in\mathcal X}\left(n_x-\frac{qn}{p}\right)^2\ll n\sqrt p\,T^3 .
\end{equation}
When $q=2$ the factor of two allowed for the common branch value in \eqref{eq:collision} is precisely the factor required by the size of $\mathcal X$.

\subsection{The common proportion on most fibres}\label{sub:proportion}

We use \eqref{eq:variance} to show that the proportion of $\mathcal C_x$ occupied by $\mathcal U$ is constant for almost all $x\in\mathcal X$. Consider the regular $x\in\mathcal X$ satisfying
\begin{equation}\label{eq:typical}
 |n_x-qn/p|\le p^{4/5},\qquad E_x\le p^{1/20}.
\end{equation}
Only $o(p)$ elements of $\mathcal X$ are excluded. Indeed, the first inequality fails at most $O(p^{9/10}T^3)$ times, using \eqref{eq:variance} and $n\le2p^2$. If the second fails, then $\ord(w)\le2m_x\le4p^{19/20}$. This excludes at most $4p^{19/20}T$ values by \eqref{eq:sign}. Here $T=p^{o(1)}$ by the divisor estimate in Section~\ref{sec:small}.

At every such $x$, the proportion of $\mathcal C_x$ in $\mathcal U$ is
\begin{equation}\label{eq:proportion}
 r_x=\ell n_x/N_x=bn/p^2+O(p^{-1/5}).
\end{equation}
Its reduced denominator divides $E_x$, since $m_x\mid n_x$. Two distinct fractions with these denominators differ by at least $p^{-1/10}$. For sufficiently large $p$ this exceeds the maximum possible difference between the $r_x$ for $x$ satisfying \eqref{eq:typical}. Thus all these proportions have a common value $r$.

Both signs $\sigma_x$ occur in \eqref{eq:typical}. Indeed,
\[
 \chi(x^2-4)=(w-w^{-1})^{p-1}=e_x\sigma_x .
\]
For $x=\rho v$ with $v\in\F_p$, each sign occurs $p/2+O(1)$ times before the exclusions, since $\rho^2\in\F_p^\times$ and
\[
 \sum_{v\in\F_p}\chi(v^2-a)=-1\qquad(a\ne0).
\]
Indeed $p$ plus the sum counts $(v-u)(v+u)=a$ and each of the $p-1$ choices of the first factor gives one pair. When $q=2$, prescribing $\chi(x-2)$ and $\chi(x^2-4)$ gives $p/4+O(1)$ of each combination. Away from $\pm2$ the product of the two characters is $\chi(x+2)$, and the sum of a character of a monic linear polynomial is zero by equal numbers of squares and nonsquares. Expanding the product of the two sign indicators now gives the count. Both signs still occur after removing $o(p)$ values.

It follows that the denominator of $r$ divides $\gcd(p-1,p+1)=2$. We now show that $r$ is an integer.

\textbf{Case 1. Two negative Frobenius signs.}
We chose $e_x=-1$, so $w^{N_x}=-1$. Thus $w^2$ is a nonsquare in $\mu_{N_x}$, and the index $E_x$ of its subgroup is odd.

\textbf{Case 2. All signs positive, with a double line.}
Here $\ell=2$. The denominator of $r$ divides both $(p-1)/2$ and $(p+1)/2$.

\textbf{Case 3. All signs positive, with no double line.}
In this case we use invariance under $R_z$. We first check that $f_x$ is not a square in $k[X]$. Suppose
$f_x(X)=(X^2-AX/2+c)^2$. Comparing coefficients of $X^2$ and evaluating at $\pm2$ gives
\[
 D=-4-A^2/4-2c,\qquad
 4-A+c=\alpha(B-C),\qquad 4+A+c=\beta(B+C)
\]
for $\alpha,\beta\in\{1,-1\}$. If $\alpha=\beta$, then
$A=\alpha C$ and $D=4-2\alpha B-A^2/4$. If $\alpha=-\beta$, then
$A=-\alpha B$ and $D=4+2\alpha C-A^2/4$.
These are instances of \eqref{eq:bad} in the $y$- and $z$-directions, respectively.

There are $p/4+O(\sqrt p)$ regular values with
\[
 \chi(x+2)=\chi(f_x(x))=-1 .
\]
Away from the at most six nonregular values the indicator is
$(1-\chi(x+2))(1-\chi(f_x(x)))/4$.
The three polynomials $X+2,f_x(X),(X+2)f_x(X)$ are nonsquares over $k$, the last by its odd degree. Hence \eqref{eq:charbound} gives the count after expansion. Some such $x$ satisfies \eqref{eq:typical}.

For this $x$, write $x+2=(w+1)^2/w$. Then $\chi(x+2)=(w+1)^{p-1}w^{-(p-1)/2}$. The first factor is $1$ for $\sigma_x=1$ and $w^{-1}$ for $\sigma_x=-1$, by \eqref{eq:sign}. Thus $\chi(x+2)=w^{-N_x/2}=w^{N_x/2}$. If we write $w=\zeta^a$ for a generator $\zeta$ of $\mu_{N_x}$, then $a$ is odd. Hence $E_x=\gcd(2a,N_x)$ is twice an odd integer.

The involution $R_z$ exchanges $u,v$ in \eqref{eq:uv}. For a point above $x$ we have
\[
 (v/u)^{N_x/2}=\chi(\kappa_x)=\chi(f_x(x))=-1.
\]
For $\sigma_x=1$ this follows from $v/u=\kappa_x/u^2$ with $u\in\F_p^\times$. For $\sigma_x=-1$ it follows from $v/u=u^{p-1}$ and $u^{p+1}=\kappa_x$. The rotation multiplies $u$ by the square $w^2$ in $\mu_{N_x}$, so no power of the rotation can multiply the parameter by the nonsquare ratio above. Since $R_z(R_zR_y)R_z=(R_zR_y)^{-1}$, the involution $R_z$ pairs distinct rotation cycles and $2m_x\mid n_x$. The denominator of $r$ divides the odd number $E_x/2$.

\begin{proof}[Proof of Proposition~\ref{prop:variance}]
Since $n\le|\mathcal C|/2$, \eqref{eq:classcount} and \eqref{eq:proportion} give $0\le r\le1/2+o(1)$. By Section~\ref{sub:proportion} this implies $r=0$, so $s=o(p)$. Expanding $\sum_{n_x>0}(n_x-n/s)^2\ge0$ and using \eqref{eq:variance} give
\[
 n^2/s\le\sum_{x\in\mathcal X}n_x^2
 \le qn^2/p+O(n\sqrt p\,T^3).
\]
The first term on the right is at most $n^2/(2s)$ for sufficiently large $p$. By \eqref{eq:cycles} and \eqref{eq:largestprime},
\[
 n\ll s\sqrt p\,T^3\ll\sqrt{np}\,T^{9/2}.
\]
This gives \eqref{eq:halfbound}.
\end{proof}

\section{The points outside the large orbits}\label{sec:middle}

Each class $\mathcal C$ contains an orbit of size greater than $|\mathcal C|/2$. Otherwise Proposition~\ref{prop:variance} would bound the size of every orbit in that class by $O(pT^9)=o(|\mathcal C|)$. By adding whole orbits until their total size first reached or exceeded $|\mathcal C|/3$, we would obtain an invariant set of size between $|\mathcal C|/3$ and $|\mathcal C|/2$, contradicting the same proposition.

Let $\mathcal R$ be the complement in $S_e$ of these $b$ orbits. Applying Proposition~\ref{prop:variance} to the rest of each class and including the $O(1)$ common fixed points gives
\begin{equation}\label{eq:smallres}
 |\mathcal R|\ll pT^9,\qquad H(\mathcal R)\ll \sqrt p\,T^5 ,
\end{equation}
where the second estimate follows from \eqref{eq:largestprime} and we set $H(\varnothing)=0$. We use the second estimate to bound the rotation periods in $\mathcal R$ after excluding a bounded number of coordinate values on each axis.

\subsection{Two double covers of the line}

On a fibre with $x\ne\pm2$ and $f_x(x)\ne0$, a varying coordinate along a rotation cycle has the form $c+at+b/t$ with $ab\ne0$ and $t$ in a group of roots of unity. Writing this coordinate as $s+s^{-1}$, we want to bound how often the eigenvalue $s$ has small order. We allow the two double covers to share one branch value, as happens on surfaces with double lines.

\begin{lem}\label{lem:intersection}
Suppose $a,b\in k^\times$, $c\in k$ and
\[
 \{c+2\sqrt{ab},c-2\sqrt{ab}\}\ne\{2,-2\}.
\]
For $p$ sufficiently large and $1\le m\le p^{2/3}$, $1\le d\le2m$ with $p\nmid md$, we have
\begin{equation}\label{eq:intersection}
 \#\{(t,s)\in\mu_m\times\mu_d:c+at+b/t=s+s^{-1}\}\le 12m^{2/3}.
\end{equation}
\end{lem}

\begin{proof}
\textbf{Step 1. Local orders.}
Regard $y=c+at+b/t=s+s^{-1}$ as an indeterminate. The field $L=k(t,s)$ is obtained over $k(y)$ by adjoining the square roots of
\[
 D_1=(y-c)^2-4ab,\qquad D_2=y^2-4 .
\]
Each polynomial and their product have a simple zero, since the two root sets differ. Thus none is a rational square. In particular $\sqrt{D_2}$ cannot equal $r+u\sqrt{D_1}$ with $r,u\in k(y)$, since squaring would give $ru=0$ and then a square among $D_2,D_1D_2$. Hence $[L:k(y)]=4$, with independent sign choices. Both $k(t)$ and $k(s)$ have degree two over $k(y)$.

Use the expansions and the order sum \eqref{eq:ordersum} of Section~\ref{sub:localcount} with both exponents equal to one. At a finite root $y_0$ of either discriminant use $y=y_0+z^2$. There are two places, including when both discriminants vanish, since $z\mapsto-z$ reverses exactly the signs of the vanishing square roots. Every pair of finite roots of the two quadratics at $y_0$ occurs among the constant terms, by independent choice of the two signs before grouping. At ordinary finite values use $z=y-y_0$. The four places at infinity, denoted by $B_\infty$, have $y=z^{-1}$ and all four combinations $(\ord_P t,\ord_P s)=(\pm1,\pm1)$, by the products and sums of the two roots. These are all the zeros and poles of $t,s$.

\textbf{Step 2. Independent functions.}
For $m=1$ there are at most two pairs since $t=1$ and $s$ satisfies a quadratic. For $m\ge2$ put
\[
 U=t^m,\qquad V=s^d,\qquad l=\lfloor m^{1/3}\rfloor,\qquad
 \mathcal M=\{U^iV^j:0\le i,j\le l\}.
\]
The field $L$ is the splitting field over $k(U,V)$ of the separable equations $X^m=U$ and $X^d=V$. An automorphism over $k(U,V)$ takes $(t,s)$ to $(\zeta t,\eta s)$ for roots of unity $\zeta,\eta$. In
\[
 c+a\zeta t+b\zeta^{-1}/t=\eta s+\eta^{-1}/s
\]
we may replace $s$ by $s^{-1}$ while fixing $t$, since $[L:k(t)]=2$. Subtracting the resulting identity from the original one gives $\eta=\eta^{-1}$, and comparing coefficients of $t$ then gives $\zeta=\eta$. The $m$ substitutions $t\mapsto\zeta t$ over $k(t^m)$ show that $[k(t):k(U)]=m$, since $t$ satisfies a polynomial of degree $m$. Thus $[L:k(U)]=2m$, and the embedding count for the separable splitting field over $k(U,V)$ gives
\[
 [L:k(U,V)]\le2,\qquad [k(U,V):k(U)]\ge m>l .
\]
Any nontrivial linear relation among the monomials in $\mathcal M$ would give a polynomial for $V$ over $k(U)$ of degree at most $l$. Thus they are linearly independent over $k$.

\textbf{Step 3. Nonvanishing in characteristic $p$.}
Consider the $N=(l+1)^2-1$ functions $M-1$ for $M\in\mathcal M\setminus\{1\}$. Write $(t)_\infty$ for the list of pole orders of $t$, zero elsewhere, and write $\deg$ for the sum of the entries of such a list. Every linear combination has its poles bounded by
\[
 E=l m(t)_\infty+l d(s)_\infty,\qquad
 \deg E=2l(m+d)\le6p^{8/9}<p .
\]
At any place outside $B_\infty$ we expand the functions in a local parameter $z$. Elimination on these series gives a basis with distinct orders $n_1,\ldots,n_N$. Each order is less than $p$ by the pole bound and \eqref{eq:ordersum}. If the leading coefficients are $a_i$, the coefficient of $z^{\sum n_i-\Sigma}$ in the Wronskian, where $\Sigma=N(N-1)/2$, is
\[
 \left(\prod_i a_i\right)\det[(n_i)_j]_{0\le j<N,\ 1\le i\le N}
 =\left(\prod_i a_i\right)\prod_{i<h}(n_h-n_i)\ne0 .
\]
Here $(n)_j=\prod_{i=0}^{j-1}(n-i)$, including $(n)_0=1$. In evaluating the determinant the polynomials $(n)_j$ can be replaced by $n^j$ using earlier rows of smaller degree. The resulting determinant vanishes when any two variables coincide and has the same total degree and the same coefficient of $\prod_i n_i^{i-1}$ as the displayed product. A change of basis multiplies the determinant by a nonzero constant.

The derivative $d/dy$ extends to $L$ by $(\sqrt{D_i})^{\prime}=D_i^{\prime}/(2\sqrt{D_i})$, since these prescriptions respect both quadratic relations. Write $W_y=\det[(d/dy)^j(M-1)]_{0\le j<N,\,M\ne1}\in L$ and use $W_z$ for the same determinant with local derivative $d/dz$. Repeated application of the chain rule gives a triangular row transformation with diagonal entries $(dy/dz)^j$. Hence $W_z=(dy/dz)^\Sigma W_y$ and $W_y\ne0$. Define $\ord_P\mathcal W$ as the order of $W_z$ at $P$, unchanged by a local substitution with nonzero linear term. If $r$ is the number of distinct roots of $D_1D_2$, each contributes two places with $\ord_P(dy/dz)=1$, while the four places at infinity each give $-2$. All other orders of this derivative are zero. Thus by \eqref{eq:ordersum},
\[
             \sum_P\ord_P\mathcal W=(2r-8)\Sigma\le0 .
\]

\textbf{Step 4. Common zeros and boundary orders.}
At every place with $U=V=1$ write $M-1=zf_M$ in a local parameter $z$. By the Leibniz rule the rows of the derivative matrix for the $zf_M$ are obtained from those for $f_M$ by a lower triangular matrix with all diagonal entries $z$. Hence
\[
 \operatorname{Wr}(zf_1,\ldots,zf_N)=z^N\operatorname{Wr}(f_1,\ldots,f_N)
\]
in any enumeration of these functions. Each such place contributes at least $N$ zeros. Every parameter pair occurs at a finite place by Step 1, and distinct pairs have disjoint sets of places since their constant terms differ. The columns and all their local derivatives are regular at every finite place. Thus the total finite contribution is at least $NI$ for $I$ equal to the count in \eqref{eq:intersection}.

At $P\in B_\infty$ put $v_P(M)=\ord_P M$. When we expand the columns $M-1$, terms with two constant columns vanish. Each remaining determinant omits precisely one of the $N+1$ monomials, including the constant monomial $1$ in the count. Since differentiation in a local parameter lowers the order by at most one,
\[
 \ord_P\mathcal W\ \ge\
 \sum_{M\in\mathcal M}v_P(M)-\max_{M\in\mathcal M}v_P(M)-\Sigma .
\]
For each $M$ the sum of $v_P(M)$ over $P\in B_\infty$ is zero. The four maxima are $l(m+d),lm,ld,0$ in some order. Using $\sum_P\ord_P\mathcal W\le0$, we obtain
\[
 NI\le 2l(m+d)+4\Sigma,\qquad
 I\le\frac{6m}{l+2}+2(N-1)\le12m^{2/3}.
\]
For the last inequality, $N=l(l+2)$, $l+2\ge m^{1/3}$ and $N-1=l^2+2l-1\le3m^{2/3}$.
\end{proof}

\subsection{The maximal period at an admissible coordinate}

To apply Lemma~\ref{lem:intersection}, we omit a bounded number of coordinate values in each direction. For regular $x$, projecting a rotation cycle in that fibre to the second coordinate gives
\[
 y=Y+at+b/t,\qquad t\in\mu_{m_x},\qquad ab=\kappa_x\ne0 .
\]
Projection to the third coordinate has the same form with $Z$ in place of $Y$. The branch values of the first function are $\{2,-2\}$ precisely when $Y=0$ and $\kappa_x=1$. On any non-Cayley surface this happens for only a bounded number of regular $x$. Indeed, $2B-xC=0$ gives at most one value unless $B=C=0$, in which case $\kappa_x=1$ reduces to $Ax+D=4$. The same argument applies to $Z$.
For each axis we omit the at most six nonregular values and the exceptions for both projections, at most eight values in all. We call the remaining values admissible.

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
If $\mathcal R$ contains no point with an admissible coordinate, then $|\mathcal R|\le 2\cdot8^2$ since any two coordinates determine the third up to two choices. Otherwise let $m$ be the largest period at an admissible coordinate of a point of $\mathcal R$, over all three directions. By \eqref{eq:smallres}, $m\le H(\mathcal R)\le p^{2/3}$ for sufficiently large $p$.

We name the axes so that a cycle attaining the maximum $m$ has constant first coordinate $x$. At most sixteen of its $m$ parameters project to excluded $y$ values, since each value has at most two preimages. For each remaining parameter $t$, choose $s$ with
\[
 Y+at+b/t=y=s+s^{-1},\qquad d=\ord(s).
\]
We have $d\mid p^2-1$ by \eqref{eq:sign} and $d\le2m$ by maximality, since the period in the $y$ direction is $\ord(s^2)$. The two branch sets differ by our choice of $x$. Summing the bound in Lemma~\ref{lem:intersection} over the possible values of $d$ gives
\[
 m\le16+12Tm^{2/3},\qquad m\ll T^3.
\]
Every occurring admissible coordinate therefore has eigenvalue order at most $2m$ dividing $p^2-1$. Each coordinate takes at most $8+2mT$ values on $\mathcal R$, so
\[
 |\mathcal R|\le 2(8+2mT)^2\ll T^8=p^{o(1)} .
\]
The set $\mathcal R$ is rotation invariant. If it had at least $2^{33}$ points, Theorem~\ref{thm:gap} with $H(\mathcal R)\le|\mathcal R|$ would give $p\le p^{o(1)}$. Thus $|\mathcal R|<2^{33}$ for all sufficiently large $p$. The asserted orbit sizes follow from \eqref{eq:classcount}. All constants in the argument are absolute.
\end{proof}

\section{Reduction of finite orbits}\label{sec:return}

\subsection{Reduction of algebraic data}\label{sub:reduction}

Take any finite list of algebraic numbers. Include the inverses of those whose nonvanishing we wish to preserve, and take a field $K_0$ containing all the roots of their minimal polynomials, generated by these roots. The embedding argument in Lemma~\ref{lem:spread} gives $K_0=\Q(\theta_0)$, and every embedding over $\Q$ permutes the roots, hence is an automorphism. Let $g_0$ be the monic minimal polynomial of $\theta_0$ of degree $m$, and let $b$ be a common positive denominator of its coefficients. Then $\theta=b\theta_0$ generates the same field and has monic minimal polynomial $g(X)=b^m g_0(X/b)\in\Z[X]$. Expand all listed elements and all conjugates of $\theta$ in the power basis and let $B_*$ be a common positive denominator. For $p\nmid B_*$ every root of $g\bmod p$ in $k$ defines a reduction
\[
 \Z[1/B_*][\theta]\longrightarrow k
\]
by evaluation, since division by the monic $g$ gives unique representatives of smaller degree. An element whose inverse was included stays nonzero. From
$g(X)=\prod_\sigma(X-\sigma\theta)$, with $\sigma$ running over the automorphisms, every other possible image of $\theta$ is obtained by first applying one such $\sigma$. Enlarge the list of denominators to include all conjugate expressions if necessary. Thus the reduced image of a Galois-stable finite set is independent of the root chosen. Two different choices of field are compared inside a common splitting field. A generator in the smaller field has all its conjugates among the images under embeddings of the larger one, by successive extension of embeddings. The reduced factorization therefore gives the same set in both constructions.

There are arbitrarily large primes at which all the data reduce to $\F_p$. Choose an integer $t_*$ with $a=g(t_*)\ne0$. Let $M_*$ be the product of any finite list of forbidden primes, including the divisors of $B_*$. Then
\[
             \frac{g(t_*+aM_*h)}a\in1+M_*\Z\qquad(h\in\Z)
\]
by expansion. Choose $h$ making the absolute value exceed one. Any prime divisor lies outside the list and gives a root of $g$ in the prime field.

\subsection{A finite set of possible coordinates}

Let $S$ have algebraic coefficients and differ from $S_{0,0,0,4}$. Set $M_0=2^{33}$. Every finite union of finite $\G$-orbits on $S(\ol\Q)$ has fewer than $M_0$ points. Indeed, for any given union of size $n$, we may reduce the coefficients and all its points at primes of arbitrarily large residue characteristic $p$, preserving distinctness, the action and the exclusion of the Cayley parameters. If $n\ge M_0$, Theorem~\ref{thm:gap} with $H\le n$ gives $p\le2^{14}n^2(1+\log(2n))$, a contradiction. It follows that $|E(S)|<M_0$.

To bound the set of possible first coordinates, we form the monic polynomial
\begin{equation}\label{eq:finite}
 P_x(X)=f_x(X)\prod_{1\le m<M_0}\big(T_{2m}(X)-2\big)
\end{equation}
and define $P_y,P_z$ analogously. In characteristic zero or odd characteristic, the first coordinate of every point on an orbit of size less than $M_0$ is a root of $P_x$. The factor for $m=1$ accounts for $\pm2$, and $f_x$ accounts for centres. At all other points \eqref{eq:rotation} implies $w^{2m}=1$ for the period $m<M_0$. The same conclusion holds for the other coordinates. For a finite orbit on $S(\C)$, using one more than its size in place of $M_0$ gives three polynomials over $\ol\Q$, so the coordinates are algebraic.

Let $\mathcal L$ be the product of the three sets of roots in $\ol\Q$. The largest $\G$-invariant subset of $\mathcal L\cap S$ is precisely $E(S)$. To obtain it we repeatedly remove points whose image under some involution lies outside the current set. Each removal preserves every invariant subset, and the procedure terminates since $\mathcal L$ is finite.

\subsection{Specialization of the finite set}

Apply Section~\ref{sub:reduction} to the coefficients, changes of variables, roots and nonzero scaling factors, keeping the latter invertible. Include the inverses of the nonzero entries of $(A,B,C,D-4)$, of the nonzero differences in \eqref{eq:bad} for every ordering and sign, and of all nonzero entries among the following data.
\begin{itemize}
\item a difference of distinct roots for the same coordinate,
\item a nonzero value of the defining polynomial of $S$ at a point of $\mathcal L$,
\item a nonzero coordinate of $R_i(P)-Q$ for $P,Q\in\mathcal L$ and $i=x,y,z$.
\end{itemize}
The monic factorizations in \eqref{eq:finite} reduce to complete factorizations over $k$. Thus every geometric root after reduction is the reduction of a root on our list. Membership in the surface and adjacency within the product are unchanged, so the same deletion procedure gives exactly the reduction of $E(S)$. Every orbit of size less than $M_0$ in characteristic $p$ lies in this reduced set.

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:general}]
We apply this argument to the normalization of the fixed surface. Outside a finite set of primes, each equality in \eqref{eq:bad} holds after reduction precisely when it holds in characteristic zero. By Theorem~\ref{thm:uniform} the complement of the $b$ large orbits has size less than $M_0$ and hence lies in the reduction of $E(S)$. Conversely, that reduction is invariant and contains fewer than $M_0$ points. It cannot meet any of the $b$ large orbits $\Or_1,\ldots,\Or_b$ once $p$ is sufficiently large. Thus
\[
 S_e\setminus\bigcup_{i=1}^b\Or_i
   =S_e\cap\operatorname{red}_{\mathfrak p}(E(S)).
\]

The inverse of \eqref{eq:normalize} takes this intersection to $V(\F_p)\cap\operatorname{red}_{\mathfrak p}(E(V))=E_p(V)$. Indeed the change conjugates each move, and the signs describe exactly the rational points before normalization. In the original coordinates $E(V)$ is Galois stable because the moves have rational coefficients. Section~\ref{sub:reduction} proves independence of the reduction. Every orbit through an $\F_p$-point stays rational since the moves are defined over $\F_p$.

For nondegenerate parameters $b=1$. This gives both transitivity assertions, using $a_i=1$ and $\delta=-1$ for \eqref{eq:surface}. If a double line occurs, Section~\ref{sub:reduction} gives infinitely many primes at which all three $r_i$ reduce to $\F_p^\times$. All signs are then positive, and the complement consists of two or four orbits of size $p^2/b+O(p)$ each. The union of any $b/2$ of them and its complement within this set give the two invariant parts.
\end{proof}

In particular, let $P\in V(\Q)$ have infinite orbit and suppose the normalized parameters are nondegenerate. Keep one nonzero coordinate difference between $P$ and each point of $E(V)$ invertible in Section~\ref{sub:reduction}. For all sufficiently large $p$ the reduction of $P$ then belongs to the single large orbit. The three root exchanges are polynomial over the ring obtained by inverting the denominators of their coefficients. Inverting also the denominators of $P$ fixes one ring for its entire orbit. Every word commutes with reduction, so the image of $\G P$ is exactly $V(\F_p)\setminus E_p(V)$.

On the Cayley cubic, the reductions of finite orbits exhaust the surface. To see this, write $T(u)=u+u^{-1}$. The map
\[
 (u,v)\longmapsto\big(T(u),T(v),-T(uv)\big)
\]
from pairs of nonzero elements is surjective over an algebraically closed field. Indeed $T(u)T(v)=T(uv)+T(u/v)$ and $T(uv)T(u/v)=T(u)^2+T(v)^2-4$, so the two possible third coordinates are $-T(uv)$ and $-T(u/v)$. The three involutions lift respectively to
\[
 (u,v)\mapsto(uv^2,v^{-1}),\qquad
 (u,v)\mapsto(u^{-1},u^2v),\qquad
 (u,v)\mapsto(u,v^{-1}).
\]
For example the new first coordinate in the first move is $T(v)T(uv)-T(u)=T(uv^2)$, and the product of the new parameters is $uv$. Interchanging $u,v$ gives the second formula, and the third exchanges the two displayed roots. The maps preserve $\mu_m^2$ for every $m$. Pairs of roots of unity therefore give infinitely many points on finite orbits in characteristic zero, since at most two values of $u$ give a specified first trace. Over $\ol{\F}_p$ every nonzero parameter is a root of unity of order prime to $p$ and lifts to a root of unity of the same order. Indeed, for $p\nmid m$ the factorization of $X^m-1$ reduces without collisions since its derivative is nonzero at every root. Reduction therefore gives a bijection on the $m$th roots and on the $d$th roots for every $d\mid m$. Thus the reductions of the finite orbits already cover the entire geometric surface.

\begin{example}\label{ex:two}
Consider the surface
\[
             x^2+y^2+z^2+xyz=-\tfrac{17}{2}z+21.
\]
Here $A=B=0$ and $D+2C=4$, so the section at $z=2$ is $(x+y)^2=0$. The opposite section fails the constant equation in \eqref{eq:bad}, and on the other axes the two transverse coefficients are $0,-17/2$, which are unequal up to sign. Thus there is exactly one double line. We can see the two classes directly on rational points.

For $r=3,4$, set $P_r=(r,-r,2)$. These points satisfy the equation since both sides equal $4$ at $P_r$. The first coordinate is regular over $\Q$, as
\[
 f_x(r)=(r^2-4)(r^2-21)+289/4=(r^2-25/2)^2\ne0 .
\]
The larger real root $w=(r+\sqrt{r^2-4})/2$ exceeds one, so multiplication by $w^2$ in \eqref{eq:rotation} gives infinitely many points since $uv\ne0$. Hence $P_r\notin E(S)$. For all sufficiently large $p$ the reductions still avoid $E_p(S)$, by preserving a nonzero coordinate difference between each $P_r$ and every point of $E(S)$. At $P_r$ the value $z'-2$ after the third move is $r^2-25/2$, respectively $-7/2$ and $7/2$. At $p\equiv3\bmod4$ with $p>7$ these have opposite quadratic characters, since $(-1)^{(p-1)/2}=-1$. The invariant in \eqref{eq:class} separates the reductions. Given any finite list of such primes, let $N$ be their product times $3\cdot7$. Since $4N-1\equiv3\bmod4$, at least one prime divisor is $3\bmod4$. It lies outside the list and exceeds $7$, since it divides neither $3$ nor $7$. In fact Theorem~\ref{thm:uniform} and the specialization argument give two orbits on the complement for every sufficiently large prime.
\end{example}

\end{document}